\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXrevision\else\ifdefined\luatexversion\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{xurl}
\usepackage[unicode,hidelinks,pdfauthor={Changlong Du},pdfcreator={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}{Remark}[section]

\numberwithin{equation}{section}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\E}{\mathbb{E}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\Tr}{\operatorname{Tr}}

\title[Bilinear sums and fixed shifts of primes]{Bilinear Sums up to the One-Third Range and Fixed Shifts of Primes in Characteristic Two}

\author[Changlong Du]{Changlong Du}
\address{Independent Researcher \textup{(ORCID: \texttt{0000-0002-2506-2270})}}
\email{duchanglong666@gmail.com}


\begin{document}
\hypersetup{pdftitle={Bilinear Sums up to the One-Third Range and Fixed Shifts of Primes in Characteristic Two}}
\ifdefined\XeTeXrevision\fi

\newcommand{\I}{\mathcal I}
\newcommand{\one}{\mathbf 1}
\newcommand{\Lam}{\mathcal L}
\newcommand{\dd}{\operatorname{deg}}
\newcommand{\Sh}{\mathcal B}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Gg}{\mathcal G}
\newcommand{\vphi}{\varphi}
\newcommand{\Av}{\mathop{\mathbb E}\nolimits}
\newcommand{\mm}{\mathfrak m}
\begin{abstract}
Let $q$ be a fixed power of $2$, and let $0\ne h\in\Fq[T]$. For $f=\mu$ and for $f=\lambda$ we prove that
\[
 \frac{1}{\#\I_n}\sum_{P\in\I_n} f(P+h)
 \ll_{q,h} \frac{(\log n)^2}{n\log\log n},
\]
where $\I_n$ denotes the monic irreducibles of degree $n$. This is an analogue, over every fixed finite field of characteristic two and with an explicit rate, of the recent result of L\"u, Wang and Wu on $\mu(p+2)$ for rational primes. Since $P+h$ is squarefree for a positive proportion of the primes $P$, each sign of $\mu(P+h)$ occurs for asymptotically half of the primes $P$ with $P+h$ squarefree. We also obtain cancellation when $P+h$ has no prime divisor of degree at most $z$, for every $z\to\infty$ with $z=o(n)$; over $\Ftwo$ the linear factors that do not divide $h$ divide every $P+h$ and must be omitted from this condition. The proof combines a bilinear estimate for $f(ab+h)$ that reaches $\deg a-2\deg b\ge\lfloor\sqrt{\deg(ab)}\rfloor$, obtained from two derivative coordinates of $a$ and a cubic character sum, with an estimate for progressions averaged over moduli that have a prime factor of prescribed degree. No Riemann hypothesis for curves is used.
\end{abstract}
\maketitle

\section{Introduction and main results}
\label{sec:intro}

Chowla's conjecture predicts that the M\"obius function $\mu$ and the Liouville function $\lambda$ have no bias along polynomial sequences. Along shifted primes the simplest instance asks whether $\sum_{p\le x}\mu(p+h)=o(\pi(x))$ for each fixed $h\ne0$. As L\"u, Wang and Wu point out, this question goes back at least to Hildebrand's work on multiplicative functions at shifted primes~\cite{Hildebrand1989}. In a recent preprint L\"u, Wang and Wu~\cite{LWW2026} prove the case $h=2$ over the integers, and they show that each sign of $\mu(p+2)$ occurs for asymptotically half of the primes $p$ with $p+2$ squarefree. In this paper we prove the analogue of both statements in $\Fq[T]$ for every fixed $q$ of characteristic two, including $q=2$. The proof gives an explicit rate and applies equally to $\lambda$ and to every fixed nonzero shift.

Write $\M_n$ and $\I_n$ for the monics and the monic irreducibles of degree $n$ over $\Fq$, where $q=2^r$ is fixed, $r\ge1$. Put $I_n=\#\I_n$ and use the term prime for any monic irreducible polynomial. For any nonzero polynomial $F$, let $\Omega(F)$ denote the number of prime factors of $F$ counted with multiplicity, so that $\lambda(F)=(-1)^{\Omega(F)}$, and $\mu(F)$ agrees with $\lambda(F)$ on squarefree polynomials and vanishes otherwise. We put both functions equal to zero at zero.

\begin{theorem}[Shifted primes]\label{th:prime}
For every fixed $0\ne h\in\Fq[T]$ and $f\in\{\mu,\lambda\}$ we have, as $n\to\infty$,
\begin{equation}\label{eq:prime}
 \left|\frac1{I_n}\sum_{P\in\I_n}f(P+h)\right|
 \ll_{q,h}\frac{(\log n)^2}{n\log\log n}.
\end{equation}
\end{theorem}

The condition $h\ne0$ is necessary since both functions take the value $-1$ at every prime. The primes form a proportion of order $1/n$ of $\M_n$, so a bound for the signed sum over all of $\M_n$ gives no control over the sum restricted to primes. The restriction also produces a genuine dependence on $h$: even the positive and negative parts of the M\"obius sum have limits that depend on $h$, as the following corollary shows.

\begin{corollary}\label{cor:signs}
Put $|Q|=q^{\deg Q}$ for a prime $Q$, and let
\[
 c_q(h)=\prod_{Q\nmid h}\left(1-\frac1{|Q|(|Q|-1)}\right)>0.
\]
For either sign $\epsilon\in\{-1,1\}$ we have
\[
 \frac{\#\{P\in\I_n:\mu(P+h)=\epsilon\}}{I_n}\longrightarrow\frac{c_q(h)}2,\qquad
 \frac{\#\{P\in\I_n:\lambda(P+h)=\epsilon\}}{I_n}\longrightarrow\frac12 .
\]
Among the primes for which $P+h$ is squarefree each M\"obius sign has limiting proportion $1/2$. The error in this conditional proportion and in the Liouville proportion is $O_{q,h}((\log n)^2/(n\log\log n))$.
\end{corollary}

The constant $c_q(h)$ is the density of primes $P$ with $P+h$ squarefree; it is the linear case of Lando's theorem~\cite[Theorem~1]{Lando2015}, and Section~\ref{sec:sieve} gives a direct argument that exhibits the local factors.

\subsection{Sifting the shifted polynomial}
For $z\ge1$ put
\begin{align*}
 \mathcal Q_z&=\{Q:\ Q\text{ prime},\ \deg Q\le z,\ Q\nmid h,\ |Q|\ge4\},
 &V_h(z)&=\prod_{Q\in\mathcal Q_z}\left(1-\frac1{|Q|-1}\right),\\
 \mathcal R_n(z)&=\{P\in\I_n:\ Q\nmid P+h\ \ (Q\in\mathcal Q_z)\},
 &R_n(z)&=\#\mathcal R_n(z).
\end{align*}
If $n>z$, a prime divisor of $h$ of degree at most $z$ never divides $P+h$. In contrast, a prime $Q$ of norm $2$ not dividing $h$ always divides $P+h$. For instance, $P+1$ over $\Ftwo$ has both $T$ and $T+1$ as factors whenever $n>1$. This is why $\mathcal Q_z$ excludes the primes of norm $2$.

\begin{theorem}[Sublinear roughness cutoff]\label{th:rough}
Let $h\ne0$ be fixed. For every integer sequence $z=z(n)\to\infty$ with $z=o(n)$,
\begin{equation}\label{eq:rough}
 R_n(z)\sim I_n V_h(z)\asymp_{q,h} I_n/z,\qquad
 \frac1{R_n(z)}\sum_{P\in\mathcal R_n(z)}f(P+h)\longrightarrow0
 \quad(f=\mu,\lambda).
\end{equation}
For $q\ge4$, or for $q=2$ and $T(T+1)\mid h$, this is the full restriction that every prime factor of $P+h$ have degree greater than $z$. For $q=2$ and $x\in\Ftwo$ with $h(x)=1$, the conditional proportion on $\mathcal R_n(z)$ for which $T-x$ occurs exactly once tends to $1/2$. If $h(0)=h(1)=1$, the proportion for which both occur exactly once tends to $1/4$.
\end{theorem}

\begin{remark}[Scope of the results]\label{rem:scope}
Theorem~\ref{th:prime} is not a count of prime pairs. It controls the sign of $f(P+h)$ summed over all factorization types of $P+h$, and it gives no information on how often $P+h$ is prime. Theorem~\ref{th:rough} does not reach $z\asymp n$ either, so it does not separate the primes among the rough values of $P+h$. The rate in \eqref{eq:prime} comes from the sieve and not from the two bilinear estimates below, whose savings are much larger; we explain its origin in Section~\ref{sec:outline}. Finally, for $q=2$ the primes of norm $2$ not dividing $h$ cannot be sifted out, as explained before Theorem~\ref{th:rough}; for them Theorem~\ref{th:rough} only describes how often they occur exactly once.
\end{remark}

\subsection{Related work}
We first compare our results with the integer case. L\"u, Wang and Wu~\cite[Theorems~1 and~2]{LWW2026} prove $\sum_{p\le x}\mu(p+2)=o(\pi(x))$ and the equidistribution of the two signs on the squarefree support. Their theorems concern the shift $2$ and the function $\mu$, and they state no rate. In Remarks~1--3 of~\cite{LWW2026} they indicate that the method should extend to other bounded multiplicative functions satisfying a hypothesis of Bombieri--Vinogradov type, such as $\lambda$, that it should give $O(\pi(x)/(\log\log x)^A)$ for every $A>0$, and that shifts $h\asymp x$ can be handled under a quasi-Riemann hypothesis for Dirichlet $L$-functions. Theorem~\ref{th:prime} and Corollary~\ref{cor:signs} are function field analogues of these statements; in contrast to~\cite{LWW2026} they include $\lambda$ and every fixed shift and give a rate. Hughes~\cite[Theorem~3]{Hughes2026} compares logarithmically weighted sums $\sum_{p\le x}(\log p)f(p+\nu)$ of bounded multiplicative functions with a sifted model of the primes, adapting the method of~\cite{LWW2026}. The error in this comparison is $O(x(\log x)^{-1/2+\eta})$ uniformly in $f$. His averages carry the weight $\log p$, while ours are unweighted averages over a single degree.

\begin{remark}[Comparison with the integer argument]\label{rem:lww}
The argument of~\cite{LWW2026} introduces auxiliary weights, reduces the problem to Type~I and Type~II sums, and bounds the Type~II sums after a major arc approximation by a moment estimate for associated operators \cite[Sections~2--4]{LWW2026}. Like~\cite{LWW2026} we reduce to a Type~I and a Type~II estimate, but we use neither auxiliary weights nor a major arc approximation or operator moments. Instead we keep a Bonferroni-type sieve for the primes (Section~\ref{sec:sieve}) and obtain the bilinear information from an identity special to characteristic two. Every polynomial splits as $F=F_0^2+TF_1^2$ with $F'=F_1^2$, and by the local formula of Wang, Du and Song~\cite[Theorem~3.1]{WDS2026} the M\"obius function on a layer with fixed derivative is, up to a sign depending only on the degree, a product of local factors at the primes of the derivative, and at the simple primes these factors are additive characters of cubic expressions. A feature of the function field setting that we also use is that two distinct monic prime moduli of degree $D$ admit exact simultaneous completion in every degree at least $2D$. This exact completion has no direct analogue over the integers.
\end{remark}

Over polynomial rings, Carmon~\cite{Carmon2015} studied M\"obius correlations in characteristic two as the field grows. Sawin and Shusterman~\cite{SawinShusterman2022} obtained fixed-field results on Chowla correlations and twin primes in odd characteristic under size hypotheses on the field. A closer analogue in odd characteristic is their Corollary~6.1~\cite{SawinShusterman2022}, which estimates a product of M\"obius values on linear forms with one von Mangoldt weight under a lower bound on $q$ depending on the characteristic and the parameters. The manuscript~\cite{PW2026} treats $\sum_{F\in\M_n}\Lambda(F)\prod_i\mu(F+h_i)$ over sufficiently large odd prime fields; its stated threshold for one shift is $q=p\ge8\,624\,269$~\cite[Theorem~1.1(i)]{PW2026}. In characteristic two Conn~\cite[Theorems~1.4--1.6]{Conn2026} gives prime-pair estimates for $q\ge2^{19}$. Counting primes $P$ for which $P+h$ is prime asks for a particular factorization type, whereas in \eqref{eq:prime} all factorization types enter with their signs.

The prime restriction in Wang, Du and Song~\cite[Theorem~1.1(ii)]{WDS2026} is on the square root of the derivative of an odd-degree polynomial. We use the same splitting, now for auxiliary multiples of a long variable, and we impose the prime restriction on the product of that variable with a second polynomial separately by a sieve. The one-point Walsh estimate that we use for small moduli is a special case of~\cite[Theorem~1.2]{DuUniform}.

\subsection{Comparison with Conn's bilinear sums}\label{sec:verify}
Conn~\cite{Conn2026} works over $\Fq$ with $q=2^a$. His Theorems~1.4--1.6, for $q\ge2^{19}$, concern $\sum_{F\in\M_n}\Lambda(F)\Lambda(F+h)$ and the number of primes $P$ for which $P+h$ is prime; his Theorem~1.1, under a separate lower bound on $q$ depending on the number of shifts, concerns $\sum_{F\in\M_n}\prod_i\mu(F+h_i)$ over all monic $F$. None of these statements is a bound for $\sum_{P\in\I_n}\mu(P+h)$. The proof of Theorem~1.4, however, writes $\Lambda=\mu*\deg$, treats the divisors of degree at most $L_{\mathrm C}=\lfloor9n/20\rfloor$ by the Riemann hypothesis for Dirichlet $L$-functions~\cite[Proposition~7.1]{Conn2026}, and shows in~\cite[Sections~7.2--7.3]{Conn2026} that
\[
 R(i,j)=\sum_{\substack{ab+h=cd\\
    \deg a=n-i,\ \deg b=i\\\deg c=n-j,\ \deg d=j}}
       \mu(a)\mu(c)
 \ll_{q,h}(n+1)^5q^{(1-1/20000000)n}
\]
for all $i,j<n-L_{\mathrm C}$ with $i+j<n$, where the four polynomials are monic. For $j=0$ we have $d=1$ and $c=ab+h$, so in the expansion of $\sum_{F\in\M_n}\Lambda(F)\mu(F+h)$ the terms in which the factor $a$ has degree greater than $L_{\mathrm C}$ add up to $\sum_{i<n-L_{\mathrm C}}i\,R(i,0)$. In the sum $\sum_{F\in\M_n}\Lambda(F)\Lambda(F+h)$ of~\cite[Section~7.2]{Conn2026} these terms carry the weight $ij=0$, so his proof does not need them. The remaining terms involve $\mu$ in progressions to moduli of degree at most $L_{\mathrm C}$, which the Riemann hypothesis bounds in the same way; Bienvenu and L\^e~\cite[Theorem~9]{BienvenuLe2019} give bounds of this kind. After removal of the prime powers, these estimates appear to give the M\"obius case of Theorem~\ref{th:prime} for $q=2^a\ge2^{19}$, even with a power saving. This consequence is not stated in~\cite{Conn2026}. We rely only on the range $i,j<n-L_{\mathrm C}$, $i+j<n$ in which~\cite[Sections~7.2--7.3]{Conn2026} states the bound for $R(i,j)$, and we have checked neither each step of his argument for $d=1$ nor every range of the deduction. That argument does not treat $\lambda$, and the estimates of~\cite[Sections~7.2--7.3]{Conn2026}, including the exceptional-set bound~\cite[Lemma~7.2]{Conn2026}, are stated and proved only for $q\ge2^{19}$; we have not examined whether the case $j=0$ extends to smaller $q$. The cases not covered by that argument are the fields with $q<2^{19}$, including $q=2$, and the Liouville function for every $q$; for these, \eqref{eq:prime} gives an explicit rate. Our proof of Theorem~\ref{th:prime} does not expand $\Lambda$; it uses the independent bounded weights of Theorem~\ref{th:II} and the averaged progression estimate of Theorem~\ref{th:I}, both of which hold for every fixed $q$ of characteristic two.

\subsection{Two estimates for the sieve}
Unless indicated otherwise, averages over finite sets are uniform, divisors are monic, and $f$ denotes either $\mu$ or $\lambda$. Write
\[
 \Sh_f(A,B;h)=\Av_{a\in\M_A,\,b\in\M_B}\alpha(a)\beta(b) f(ab+h),
 \qquad |\alpha|,|\beta|\le1,
\]
with complex weights.

\begin{theorem}[Type II]\label{th:II}
Let $N=A+B$, $B\ge1$ and $g=N-3B$. There exists $c=c(q)>0$ such that for all sufficiently large $N$, if $g\ge\lfloor\sqrt N\rfloor$, then
\begin{equation}\label{eq:II}
 |\Sh_f(A,B;h)|\le q^{-B/2}+q^{-cg}
\end{equation}
uniformly in the weights and in $h$ with either $0\ne h$ and $\deg h<N$, or $\deg h=N+1$. In particular, with $n=\deg(ab+h)$ and $1\le B\le(1/3-\varepsilon)n$ for fixed $\varepsilon>0$, the second term may be replaced by $q^{-c_\varepsilon n}$ for $n$ sufficiently large.
\end{theorem}

\begin{theorem}[Averaged Type I]\label{th:I}
Put $\Delta=\lceil12\log_q n\rceil$ and fix $0\ne h\in\Fq[T]$. For all sufficiently large $n$, if
\[
 200l\le n,\qquad D+l+\Delta+\deg h\le \lfloor n/2\rfloor,
\]
then for any $S\subseteq\M_l$ and real $|w(d)|\le1$,
\begin{equation}\label{eq:I}
 \left|\sum_{P\in\I_D}\sum_{d\in S} w(d)
 \sum_{\substack{G\in\M_n\\G\equiv h\bmod Pd}}f(G)\right|
 \le28 n^3 q^{n-\Delta}.
\end{equation}
\end{theorem}

The numerical constants in these two theorems are not optimised. In Theorem~\ref{th:I} the factor $12$ in $\Delta$ makes $q^{-\Delta}\le n^{-12}$, which absorbs the polynomial number of pairs $(D,l)$ in the proof of Theorem~\ref{th:prime}. The condition $200l\le n$ guarantees $2l+2\Delta\le\delta n$ for large $n$, with the exponent $\delta=13/1000$ of the small-modulus estimate \eqref{eq:walsh}, and $28n^3$ is a convenient upper bound for $3(n+1)^3+4$. The constant $c$ in Theorem~\ref{th:II} can be traced through Sections~\ref{sec:third} and~\ref{sec:short}; it is very small, mainly because of the $512$th root in Lemma~\ref{lem:threebin}.

\subsection{Outline of the proof}\label{sec:outline}
We begin with the sieve, since it explains the two ranges in Theorems~\ref{th:II} and~\ref{th:I}. Let $b$ be slightly smaller than $n/3$. A monic $F$ of degree $n$ with no prime factor of degree less than $b$ is a prime, a product of two primes, or a product of three primes whose degrees all lie in $[b,n-2b]$. We remove the products of two primes with the weight $W=1-\Sigma_{b,y}$, where $\Sigma_{b,y}(F)$ counts the prime divisors of $F$ of degree in $[b,y]$ and $y$ is slightly smaller than $n/2$. A prime then has weight one, and a product of two primes whose smaller degree lies in $[b,y]$ has weight zero. Only the products of two primes with smaller degree in $(y,\lfloor n/2\rfloor]$ and the products of three primes remain, and Lemma~\ref{lem:strip} counts them trivially. Thus the lower cutoff must be close to $n/3$ so that at most three factors survive, and the marked range must reach close to $n/2$ so that it sees almost every product of two primes.

The two sieve conditions lead to the two estimates. We remove the prime factors of degree $j<b$ by an identity of Buchstab type, \eqref{eq:frac}, in which the first prime factor of least degree is separated from its cofactor without introducing any dependence between them. This produces the bilinear sums of Theorem~\ref{th:II} with $B=j<b$, so we need that theorem up to $n-3B\approx\sqrt n$. The marked term $\Sigma_{b,y}$, combined with the small divisors from a truncated inclusion--exclusion, produces the progressions $G\equiv h\bmod Pd$ of Theorem~\ref{th:I}, with $\deg P\in[b,y]$ and $\deg(Pd)$ almost as large as $n/2$.

For Theorem~\ref{th:II} with $B$ near $N/3$ we apply Cauchy--Schwarz in the long variable $a$, and we have to show that $f(as^2Q+h)f(as^2R+h)$ cancels for most pairs $Q\ne R$ of short factors, after a common square factor $s^2$ has been removed. For an auxiliary prime $\pi$ of degree $r\asymp g$, the square root $U_\pi(a)$ of $(\pi a)'$ is an additive function of $a$. On a fibre of $U_\pi$ the polynomials $\pi Q(as^2Q+h)$ have a fixed derivative, so the local formula applies to them, and at a simple prime of the derivative the local factor is an additive character of a cubic expression (\eqref{tb:local} and \eqref{tb:cube}). We mark one prime of degree $t$ in each of the two derivatives. Lemma~\ref{lem:threebin} then bounds the average along the fibre. Nine applications of Cauchy--Schwarz (Lemma~\ref{lem:nine}) remove all other local factors and leave a cubic character sum at the mark, and Lemma~\ref{lem:cubicavg} bounds this sum by a single squaring rather than by Weil's theorem. The marks are removed by averaging over $\pi$. For two distinct primes $\pi,\tau$ of degree $r$ the map $a\mapsto(U_\pi(a),U_\tau(a))$ is injective, so the two derivative coordinates are nearly independent, and a second-moment argument over $\pi$ (Section~\ref{sec:third}) shows that the number of marks is close to its mean for almost all $a$. The range $B\le2N/9$ is treated in Section~\ref{sec:short}. There we apply Cauchy--Schwarz in $a$ directly to pairs of short factors and use marks of degree larger than $B$; their mean is controlled by translation along a second axis when $20B\le n$, and by a second moment over residue frequencies in the remaining range.

The lower bound $g\ge\lfloor\sqrt N\rfloor$ in Theorem~\ref{th:II} lets the polynomial losses of the second-moment argument, such as $(N+1)^3$ in \eqref{eq:core}, be absorbed by the exponential saving, and it is used in Lemma~\ref{lem:operator} through $N<(g+1)^2$. The sieve gives an upper bound for the useful values of $g$. There are $O(g^2)$ degree triples for the products of three primes with all degrees at least $b=(n-g)/3$, and Lemma~\ref{lem:strip} shows that they form a proportion $O(g^2/n^2)$ of the primes. The choice $g\approx\sqrt n$ keeps this proportion at $O(1/n)$, while $q^{-cg}$ is smaller than every power of $n$.

The rate in \eqref{eq:prime} comes from the end of the marked range. We remove the prime factors of degree less than $\sigma=\lfloor20\log_q n\rfloor$ by inclusion--exclusion truncated after $k=\lceil7\log n/\log\log n\rceil$ factors, in the manner of Brun's sieve; the truncation error is $O(n^{-5})$. The resulting divisors $d$ have degree at most $L=k\sigma$, and Theorem~\ref{th:I} needs a further margin $\Delta+\deg h$. Hence the marked range ends at $y=\lfloor n/2\rfloor-L-\Delta-\deg h$. The products of two primes with smaller degree in $(y,\lfloor n/2\rfloor]$ form a proportion $O((L+\Delta+\deg h)/n)$ of the primes, which is $O((\log n)^2/(n\log\log n))$. Every other error in the proof is $O(1/n)$ or smaller.

\begin{remark}[The one-third barrier]\label{rem:third}
The range $B<N/3$ in Theorem~\ref{th:II} is where the second-moment argument stops. A mark $P$ of degree $t$ determines a residue class of $U_\pi(a)$ modulo $P$ only if $t$ exceeds the degree of the short factor, so $t>B$ up to lower order terms. Lemma~\ref{lem:operator} bounds the squared operator norm of the matrix of these residue conditions by $q^{2t}/t$, and the averaging over the two derivative coordinates must beat this by $q^{d+B_s}$, where $d\approx A/2$ is the degree of $U_\pi(a)$ and $B_s\approx B$ is the degree of the short factor; see \eqref{eq:cov}. With $t>B$ this requires $A/2+B>2B$, that is, $N>3B$. The sentence following \eqref{eq:cov} records this use of the excess $A-2B$.
\end{remark}

For Theorem~\ref{th:I} we use a Vaughan identity together with the multiplicative large sieve over prime moduli of degree $D$ (Lemma~\ref{lem:vaughan}) when $D$ is large compared with the cofactor. For small moduli we use the one-point Walsh estimate \eqref{eq:walsh}; it also bounds the reciprocal roots of Dirichlet $L$-functions by $q^{1-\delta}$ (Lemma~\ref{lem:weak}). This bound replaces the Riemann hypothesis for curves and suffices for the rough layers in Theorem~\ref{th:rough}.

The paper is organised as follows. Section~\ref{sec:bilinear} recalls the local formula and proves the fibre estimates for two marked rows. Section~\ref{sec:third} proves the bilinear estimate near $N/3$, and Section~\ref{sec:short} treats the shorter factors and completes the proof of Theorem~\ref{th:II}. Section~\ref{sec:typeI} proves Theorem~\ref{th:I}. Section~\ref{sec:sieve} assembles the sieve and proves Theorem~\ref{th:prime} and Corollary~\ref{cor:signs}, and Section~\ref{sec:rough} proves Theorem~\ref{th:rough}. Section~\ref{sec:formal} lists the corresponding Lean declarations.

\section{Two marked derivative fibres}
\label{sec:bilinear}

We use repeatedly the elementary relations
\begin{equation}\label{eq:pi}
 q^j=\sum_{d\mid j}dI_d,\qquad j I_j=q^j+O(q^{j/2}),\qquad
 \frac{q^j}{2j}\le I_j\le\frac{q^j}{j}\qquad (j\ge1).
\end{equation}
These are forms of the prime polynomial theorem~\cite[Theorem~2.2]{Rosen2002}. We obtain the first by factoring $T^{q^j}-T$. For the other two we bound the terms with $d<j$ by $\sum_{d\le j/2}q^d$ and check $j=1,2,3$ directly.

Both parts of the bilinear proof fix a pair of short factors, choose an auxiliary prime $\pi$, and require two polynomials derived from the two short factors to have prime divisors of a prescribed degree. We call these divisors \emph{marks}. A mark must occur only once in its own polynomial, and at least one of the two marks must be absent from the other polynomial. The local calculation uses this last asymmetry. The two parts differ in how the marks are removed afterwards. Near $N/3$ (Section~\ref{sec:third}) we use a second moment over $\pi$ together with the operator norm bound of Lemma~\ref{lem:operator}. For smaller $B$ (Section~\ref{sec:short}) the mean of the marks is controlled by translation along a second axis, or by a second moment over residue frequencies.

For $m\ge0$ put $V_m=\{x\in\Fq[T]:\deg x<m\}$, with $\deg0=-\infty$. Every $F$ has a unique decomposition
\[
 F=F_0^2+TF_1^2,\qquad F'=F_1^2.
\]
We write $F_{\mathrm{full}}=\prod_{P^a\parallel F,\,a\ge2}P^a$ for the squarefull part of $F\ne0$, including each repeated prime to its full exponent. For a prime $\pi$ denote by $U_\pi(F)$ the polynomial satisfying $U_\pi(F)^2=(\pi F)'$. All these square roots of derivatives are polynomials since $\Fq$ is perfect.

\subsection{Two rows with marked prime divisors}\label{tb:section}

We first give the odd-degree calculation of \cite[Theorem~3.1, (3.4)--(3.5)]{WDS2026}
in the notation needed here. We shall use it separately on two polynomials, and the terms
at a prime that divides both derivatives will be kept separate.

Let $D$ be monic of degree $d\ge1$, $\deg Z\le d$, and $Y=Z^2+TD^2$.
For each prime $\mathfrak p\mid D$ let $k_{\mathfrak p}=\Fq[T]/(\mathfrak p)$ and $\theta=T\bmod \mathfrak p$, and put
$\psi_{\mathfrak p}(w)=(-1)^{\Tr_{k_{\mathfrak p}/\Ftwo}(w)}$.
We claim that
\begin{equation}\label{tb:local}
 \mu(Y)=\epsilon_d\prod_{\mathfrak p^a\parallel D}\chi_{\mathfrak p,D}(Z),
 \qquad \epsilon_d\in\{1,-1\},
\end{equation}
where $\epsilon_d$ depends only on $d,q$, and $\chi_{\mathfrak p,D}(Z)$ is zero for $\mathfrak p\mid Z$
and otherwise a sign determined by $Z\bmod \mathfrak p^{2a}$. When $a=1$ and $\mathfrak p\nmid Z$,
\begin{equation}\label{tb:cube}
 \chi_{\mathfrak p,D}(Z)=
 \psi_{\mathfrak p}\left(\frac{(b+\sigma\delta)^3}{\delta^2\eta}\right),
 \quad b^2=Z'(\theta),\quad \delta^2=D'(\theta),\quad
 \eta^2=Z(\theta),\quad \sigma^4=\theta .
\end{equation}
All roots indicated here are unique in $k_{\mathfrak p}$, and $\delta\ne0$ since $\mathfrak p\parallel D$.

If a prime $\mathfrak p$ divides both $Z$ and $D$, then $\mathfrak p$ divides $Y$ and $Y'=D^2$, so $\mathfrak p^2\mid Y$. Both sides of \eqref{tb:local} then vanish, the right side because $\chi_{\mathfrak p,D}(Z)=0$. We may therefore suppose $(Z,D)=1$. Let
$z_1,\ldots,z_{2d+1}$ be the roots of $Y$; an adjacent transposition of the roots adds $1$ to
$u=\sum_{i<j}z_i/(z_i+z_j)$. As Frobenius has one cycle for each prime factor of $Y$,
the parity of the permutation is $u^q+u=\Tr_{\Fq/\Ftwo}(\beta)$, where
\[
 \beta=u^2+u=\sum_{i<j}\frac{z_iz_j}{(z_i+z_j)^2}.
\]
The element $\beta$ is Berlekamp's discriminant~\cite{Berlekamp1976}, and this is the characteristic-two form of Stickelberger's parity theorem; see also Swan~\cite[Theorem~1 and Corollary~2]{Swan1962}. Consequently $\mu(Y)=(-1)^{1+\Tr_{\Fq/\Ftwo}(\beta)}$. To evaluate this trace, set
$\zeta=Z'$, $v=D'$ and consider the differential
\[
 \omega=\frac{\mathcal N}{YD^2}\,\mathrm dT,\qquad
 \mathcal N=T(\zeta^2+Tv^2)(Z\zeta+TDv)+TZ\zeta Dv .
\]
At $z=z_i$ let $e_j$ denote the elementary symmetric function of degree $j$ in
$(z+z_\ell)^{-1}$ for $\ell\ne i$. In $Y(z+X)/(XD(z)^2)$ the coefficients of $X,X^2$
give $e_1=(\zeta^2+Tv^2)/D^2$ and $e_2=v^2/D^2$, evaluated at $z$. Since
$Z(z)=\sqrt z\,D(z)$, substitution gives
\[
 \operatorname{Res}_z\omega
  =\frac{\mathcal N(z)}{D(z)^4}=\sqrt{z^3(e_1^3+e_1e_2)}+z^2e_2 .
\]
The sum of the radicands is in $\Fq$, so under the trace we may omit the square root
after summation. Newton's identity gives
$e_1^3+e_1e_2=\sum_{\ell\ne i}(z_i+z_\ell)^{-3}+e_3$.
In the resulting sum the two orders of each pair contribute
$(z_i^3+z_\ell^3)/(z_i+z_\ell)^3=1+z_i z_\ell/(z_i+z_\ell)^2$.
Also $\sum_i z_i^j e_j=\binom{2d+1}{j+1}$, since on each subset of $j+1$ roots
the inner sum is the leading coefficient in the interpolation formula for $T^j$.
Thus the trace of the sum of the residues at the roots of $Y$ is
$\Tr_{\Fq/\Ftwo}(\beta+\Upsilon_d)$, where
$\Upsilon_d=\binom{2d+1}{2}+\binom{2d+1}{3}+\binom{2d+1}{4}$ in $\Ftwo$.

The sum of all residues vanishes, as follows directly by partial fractions on the projective line. At infinity the coefficient of $T^{-1}$ in
$\mathcal N/(YD^2)$ equals $d$ in $\Fq$, since the denominator is monic of degree $4d+1$
and only $T^3Dv^3$ can contribute to degree $4d$ in $\mathcal N$.
We conclude that $\epsilon_d=(-1)^{1+\Tr_{\Fq/\Ftwo}(d+\Upsilon_d)}$.
At the roots of $\mathfrak p\mid D$ replacing $Y$ by $Z^2$ in the denominator changes the
differential by $T\mathcal N\,\mathrm dT/(YZ^2)$, which is regular there. Grouping conjugate
residues therefore gives
\[
 \chi_{\mathfrak p,D}(Z)=
 \psi_{\mathfrak p}\left(\operatorname{Res}_{T=\theta}\frac{\mathcal N}{Z^2D^2}\,\mathrm dT\right).
\]
Adding a multiple of $\mathfrak p^{2a}$ to $Z$ leaves both $Z$ and $Z'$ unchanged modulo
$\mathfrak p^{2a}$ and hence preserves this residue.

For $\mathfrak p\parallel D$, write $\mathcal N/(Z^2D^2)=\mathcal V/D^2+\mathcal W/D$, where
\[
 \mathcal V=T\zeta(\zeta^2+Tv^2)/Z,\qquad \mathcal W=(T^2v(\zeta^2+Tv^2)+TZ\zeta v)/Z^2 .
\]
Only even powers of $T-\theta$ occur in $1/D^2$, so the residue equals
$\mathcal V'/v^2+\mathcal W/v$ evaluated at $\theta$. Using $\zeta'=v'=0$, we obtain
\[
 \frac{\zeta^3}{v^2 Z}+\frac{T\zeta^4}{v^2 Z^2}+\frac{T\zeta}{Z}+\frac{T^3v^2}{Z^2}.
\]
Under the absolute trace we can take square roots of the first and third terms
and fourth roots of the other two. The sum becomes the fraction in \eqref{tb:cube},
as asserted.

The proof of Lemma~\ref{lem:threebin} below uses two auxiliary estimates. The first removes groups of local factors by repeated differencing, and the second bounds the cubic character sums that remain at a marked prime.

\begin{lemma}[Nine differences]\label{lem:nine}
Let $m_1\ge0$, let $H_1,H_2,H_3$ be subgroups of $V_{m_1}$, and let $\Psi$ be a real function on $V_{m_1}$ with $|\Psi|\le1$. For $j=1,2,3$ let $b_j$ be a real function on $V_{m_1}$ with $|b_j|\le1$ that is constant on the cosets of $H_j$, and let $s_j\colon V_{m_1}\to\{1,-1\}$ satisfy
\[
 \prod_{S\subseteq\{1,2,3\}}s_j\Big(y+\sum_{i\in S}v_i\Big)=1
 \qquad(y\in V_{m_1},\ v_1,v_2,v_3\in H_j).
\]
Let $u_1,\ldots,u_9$ be independent random elements of $V_{m_1}$ such that $u_{3j-2},u_{3j-1},u_{3j}$ are uniform in $H_j$ for $j=1,2,3$, and write $u_S=\sum_{j\in S}u_j$. Then
\begin{equation}\label{tb:nine}
 \left|\Av_y \Psi(y)\prod_{j=1}^3 b_j(y)s_j(y)\right|^{512}
 \le \Av_{\mathbf u}\left|\Av_y
          \prod_{S\subseteq\{1,\ldots,9\}}\Psi(y+u_S)\right|.
\end{equation}
\end{lemma}

\begin{proof}
For a real function $G$ on $V_{m_1}$ write $\Delta_uG(y)=G(y+u)G(y)$.
If $|b|\le1$ is constant on the cosets of a subgroup $H$, then
\begin{equation}\label{tb:cs}
 |\Av_y b(y)G(y)|^2\le
 \Av_y\left|\Av_{u\in H}G(y+u)\right|^2
 =\Av_{u\in H}\Av_y\Delta_uG(y).
\end{equation}
The inequality is Cauchy--Schwarz on the quotient by $H$, and for the equality we
expand the square and translate $y$ by one of the two directions.

We apply \eqref{tb:cs} nine times, along $u_1,u_2,u_3\in H_1$, then $u_4,u_5,u_6\in H_2$ and $u_7,u_8,u_9\in H_3$. Before each step after the first we use $|\Av_{\mathbf u}\mathcal E_{\mathbf u}|^2\le\Av_{\mathbf u}|\mathcal E_{\mathbf u}|^2$, where $\mathcal E_{\mathbf u}$ is the inner average for the directions $\mathbf u$ already chosen. At the first step we discard $b_1$. After the third step the product of the translates of $s_1$ over the eight vertices $y+u_S$, $S\subseteq\{1,2,3\}$, is identically $1$ by hypothesis. The factors originating from $b_2$ are now products of translates of $b_2$, hence still constant on cosets of $H_2$, so we may discard them at the fourth step. The factors from $s_2$ are products of translates of $s_2$. They satisfy the same hypothesis along $H_2$ and therefore disappear after the sixth step. The last three steps do the same for the third group. Each step squares the left side, which gives the exponent $2^9=512$, and only the translates of $\Psi$ by the $2^9$ sums $u_S$ remain. This proves \eqref{tb:nine}.
\end{proof}

\begin{lemma}[Cubic averages]\label{lem:cubicavg}
Let $P$ be a prime of degree $t$, let $D$ be monic with $P\parallel D$, and let $Z(y)=Z_0+Cy$ with $Z_0,C\in\Fq[T]$ and $P\nmid C$. Let $m_1$ be an integer with $t\le m_1\le 2t$, and let $J\ge0$. Let $u_1,\ldots,u_9$ be independent random elements of $V_{m_1}$ such that each $\sqrt{\overline{Cu_j}}$, where the bar denotes reduction modulo $P$, is uniform on an $\Ftwo$-linear subspace of $k_P$ of size at least $q^J$. Then, with $u_S=\sum_{j\in S}u_j$,
\[
 \Av_{\mathbf u}\left|\Av_{y\in V_{m_1}}
          \prod_{S\subseteq\{1,\ldots,9\}}\chi_{P,D}\big(Z(y+u_S)\big)\right|
 \le 33q^{-(m_1-t)/2}+511q^{-J},
\]
where $\chi_{P,D}$ is the local factor in \eqref{tb:local}; it vanishes at $Z$ if $P\mid Z$ and is given by \eqref{tb:cube} otherwise.
\end{lemma}

\begin{proof}
We put $k=k_P$, $\Psi(y)=\chi_{P,D}(Z(y))$ and $\gamma_j=\sqrt{\overline{Cu_j}}$. For a fixed nonempty subset of $\{1,\ldots,9\}$, conditioning on all but one of its directions bounds the probability that the corresponding $\gamma_j$ have sum zero by $q^{-J}$. There are $511=2^9-1$ nonempty subsets, so the nine elements $\gamma_j$ are linearly dependent over $\Ftwo$ with probability at most $511q^{-J}$. On this event we bound the inner absolute value by $1$.

We now fix a linearly independent tuple and let $\Gamma$ be its $\Ftwo$-linear span. Each $\gamma\in\Gamma$ has the form $\gamma_S=\sum_{j\in S}\gamma_j$ for a unique subset $S\subseteq\{1,\ldots,9\}$.
We divide $y=X+PY$ with $X\in V_t$ and $Y\in V_{m_1-t}$, where the two variables
are independent and uniform, and put
\[
 \eta=\sqrt{\overline{Z_0+CX}},\qquad
 w=\sqrt{\overline{CP'Y}},\qquad
 \varrho=\sqrt{\overline{D'}},\qquad \sigma^4=\overline T .
\]
As $X$ varies, $\eta$ runs once through $k$, and since $P\nmid CP'$ and
$m_1-t\le t$, the values of $w$ form an $\Ftwo$-linear subspace $W\subset k$
of size $q^{m_1-t}$, each occurring once. Here $\varrho$ is the quantity $\delta$ of \eqref{tb:cube} for $\mathfrak p=P$; we rename it because $\delta$ denotes an exponent in Section~\ref{sec:typeI}. At the vertex $y+u_S$ the denominator
coordinate in \eqref{tb:cube} is $\eta+\gamma_S$, since $\sqrt{\overline{Z(y+u_S)}}=\eta+\gamma_S$. Differentiating
$Z(y+u_S)=Z_0+C(X+u_S)+CPY$ and reducing modulo $P$ shows that
the numerator before cubing is $w+\beta_{\gamma_S}(\eta)$, with
\[
 \beta_{\gamma_S}(\eta)=\sqrt{\overline{(Z_0+C(X+u_S))'}}+\sigma\varrho .
\]
Thus for $\eta\in\Gamma$ the product vanishes, and otherwise it is
\[
 \psi_P\left(\sum_{\gamma\in\Gamma}
       \frac{(w+\beta_\gamma(\eta))^3}{\varrho^2(\eta+\gamma)}\right)
 =\psi_P(a_\eta w^3+b_\eta w^2+c_\eta w+d_\eta).
\]
Only the leading coefficient will be needed; with
$\Phi(z)=\prod_{\gamma\in\Gamma}(z+\gamma)$ we have
\[
 a_\eta=\frac1{\varrho^2}\sum_{\gamma\in\Gamma}\frac1{\eta+\gamma}
       =\frac{\Phi'(\eta)}{\varrho^2\Phi(\eta)}.
\]
The polynomial $\Phi$ is additive: if $\Phi_0$ is the polynomial of a subspace $\Gamma_0$ and $v\notin\Gamma_0$, then the polynomial of $\Gamma_0+\Ftwo v$ is $\Phi_0(z)\Phi_0(z+v)=\Phi_0(z)^2+\Phi_0(v)\Phi_0(z)$. Hence $\Phi'$ is a constant, which is nonzero because $\Phi$ has simple roots, and the kernel of $\Phi$ on $k$ is $\Gamma$. Consequently $a_\eta\ne0$ for every $\eta\notin\Gamma$. Moreover, for $a\ne0$ the equation $a_\eta=a$ means $\Phi(\eta)=\Phi'/(a\varrho^2)$, and its solutions form at most one coset of $\Gamma$. Hence each value of $a_\eta$ occurs for at most $|\Gamma|=512$ values of $\eta$.

We still have to estimate the cubic sums over $W$. For a complete sum over $k$ Weil's theorem~\cite{Weil1948} gives the bound $2|k|^{1/2}$ (see \cite[Theorem~5.38]{LidlNiederreiter1997}); since $W$ is only a subspace, we use instead a single squaring, which suffices here. We denote by $\Sigma_\eta$ the
average of the product over $w\in W$, including $\Sigma_\eta=0$ on $\Gamma$.
For $\eta\notin\Gamma$ we expand $|\Sigma_\eta|^2$ using $w,w+v$ with $v\in W$.
The terms depending on $w$ in the absolute trace reduce to
\[
 \Tr_{k/\Ftwo}(a_\eta v w^2+a_\eta v^2w)
 =\Tr_{k/\Ftwo}\big((\sqrt{a_\eta v}+a_\eta v^2)w\big).
\]
The sum over $w$ vanishes unless $\sqrt{a_\eta v}+a_\eta v^2\in W^\perp$,
where $W^\perp$ is the annihilator under the trace pairing.
This pairing is nondegenerate, since the trace polynomial on $k$ is nonzero
of degree less than $|k|$ and multiplication by a nonzero element is onto.
Hence $|W^\perp|=|k|/|W|$, and for $v\ne0$ and $\tau\in W^\perp$, squaring
$\sqrt{c_0v}+c_0v^2=\tau$ gives $v^4c_0^2+vc_0=\tau^2$, with at most two solutions for $c_0=a_\eta$.
We conclude that for each such $v$ at most $2\cdot512\,|k|/|W|$ values of $\eta$ contribute.
Allowing all $\eta$ for $v=0$, we obtain
\[
 \Av_{\eta\in k}|\Sigma_\eta|^2
 \le\frac1{|W|}+\frac{2\cdot512}{|W|}=\frac{1025}{|W|}.
\]
Since $y$ corresponds to the pair $(\eta,w)$, Cauchy--Schwarz bounds the inner absolute value by
$\sqrt{1025/|W|}\le33q^{-(m_1-t)/2}$, where we used $1025<33^2$.
Adding the contribution $511q^{-J}$ of the dependent tuples proves the lemma.
\end{proof}

\begin{lemma}[Two marked rows]\label{lem:threebin}
For $i=1,2$ let $U_i,c_i\in\Fq[T]$, let $D_i$ be monic and let $P_i\parallel D_i$ be distinct primes
of degrees $t_i$. Let $R_0$ be monic of degree $r_0\le m$ and put $m_1=m-r_0$.
Suppose that $P_1\nmid D_2$, $P_1\nmid c_1R_0$ and that for $i=1,2$,
\begin{equation}\label{tb:freeze}
 T^2(D_1)_{\rm full}^2(D_2)_{\rm full}^2\mid c_i R_0,\qquad
 \deg(U_i+c_ix)\le\deg D_i\quad(x\in V_m).
\end{equation}
If a nonnegative integer $J$ satisfies
\[
 J\le t_1,\qquad t_1\le m_1\le 2t_1,\qquad
 t_2+J\le m_1,\qquad \deg D_i+J\le m_1+t_i\quad(i=1,2),
\]
then
\begin{equation}\label{tb:bound}
 \left|\Av_{x\in V_m}\prod_{i=1}^2
 \mu\big((U_i+c_ix)^2+T D_i^2\big)\right|
 \le \left(33q^{-(m_1-t_1)/2}+511q^{-J}\right)^{1/512}.
\end{equation}
\end{lemma}

\begin{proof}
Dividing by $R_0$, we write $x=x_0+R_0y$ uniquely, with $x_0\in V_{r_0}$
and $y\in V_{m_1}$. We fix $x_0$ and set
$A_i=U_i+c_i x_0$, $C_i=c_iR_0$, $Z_i(y)=A_i+C_iy$.
In \eqref{tb:local} the factors with $\mathfrak p^2\mid D_i$ are constant by
\eqref{tb:freeze}, and a zero among these factors makes the whole average zero.
The signs at infinity are constant as well, so we retain
$\Psi(y)=\chi_{P_1,D_1}(Z_1(y))$ and group the other simple factors according to
\[
 B_i=\prod_{\substack{\mathfrak p\parallel D_i\\ \mathfrak p\ne P_i}} \mathfrak p\quad(i=1,2),
 \qquad B_3=P_2,\qquad H_j=B_jV_{m_1-\deg B_j}\quad(1\le j\le3).
\]
The third group consists of the factor at $P_2$ in the second row, while in the first two groups a prime common to the rows is counted in each row where
it occurs, with its own local factor; in particular a prime may occur in two groups.
All $B_j$ are coprime to $P_1$, and $\deg B_j\le m_1-J$ since
$\deg B_i\le\deg D_i-t_i$ for $i=1,2$.

On any coset of $H_j$ the corresponding residues $Z_i(y)\bmod \mathfrak p$ are fixed.
The product of the factors of group $j$ can therefore be written as $b_j(y)s_j(y)$,
where $b_j$ is the indicator that all the denominators in \eqref{tb:cube}
are nonzero, and we put $s_j=1$ on cosets where $b_j=0$.
On each other coset $s_j$ is $(-1)^{\phi}$ for a polynomial function $\phi$ of degree at most two over $\Ftwo$ in the direction variable.
To see this, write $y=y_0+B_jv$ with $v\in V_{m_1-\deg B_j}$, and let $\mathfrak p$ be a prime of the group in row $i$. Then $Z_i(y)\equiv Z_i(y_0)\pmod{\mathfrak p}$ and $(C_iB_jv)'\equiv C_iB_j'v\pmod{\mathfrak p}$, so the quantity $b$ in \eqref{tb:cube} equals $\sqrt{Z_i(y_0)'(\theta)}+\sqrt{(C_iB_j'v)(\theta)}$. The numerator before cubing is therefore affine over $\Ftwo$ in $v$, while the other quantities in \eqref{tb:cube} are fixed on the coset.
Since $z^3=z^2z$ is a product of two additive functions, the claim follows, and the same description
holds after translation, with the same subgroup $H_j$.
Third differences of such a polynomial vanish, so Lemma~\ref{lem:nine} applies and gives \eqref{tb:nine}. Up to a constant sign, the average on the left of \eqref{tb:nine} is the average in \eqref{tb:bound} over the residue class of $x_0$.

We bound the right side of \eqref{tb:nine} by Lemma~\ref{lem:cubicavg} with $P=P_1$, $t=t_1$, $D=D_1$ and $Z=Z_1$, that is, $Z_0=A_1$ and $C=C_1$. Its hypotheses hold, since $P_1\parallel D_1$, $P_1\nmid C_1$ by $P_1\nmid c_1R_0$, and $t_1\le m_1\le2t_1$. Moreover the reduction of $H_j$ modulo $P_1$ has size $q^{\min(t_1,m_1-\deg B_j)}\ge q^J$, because $B_j$ is coprime to $P_1$, $J\le t_1$ and $\deg B_j\le m_1-J$. Multiplication by $\overline{C_1}$ and extraction of a square root are additive bijections of $k_{P_1}$, so each $\sqrt{\overline{C_1u_j}}$ is uniform on an $\Ftwo$-linear subspace of size at least $q^J$. The nine of them are independent because the $u_j$ are. Lemma~\ref{lem:cubicavg} therefore bounds the right side of \eqref{tb:nine} by $33q^{-(m_1-t_1)/2}+511q^{-J}$. Taking the $512$th root proves the required bound on each residue class modulo $R_0$, and averaging over $x_0$ proves \eqref{tb:bound}.

The proof uses only the divisibility $(D_1)_{\rm full}^2(D_2)_{\rm full}^2\mid c_iR_0$ from \eqref{tb:freeze}, not the factor $T^2$. We keep $T^2$ because the formal statement of this lemma contains it, and because the modulus $R_0$ chosen in Lemma~\ref{lem:cuts} contains it as well.
\end{proof}

\subsection{Fibre coordinates and division by squares}
\label{sec:cuts}

\begin{lemma}\label{lem:axis}
Let $\pi\in\I_r$, $1\le r\le A$, $d=\lfloor(A+r)/2\rfloor$ and $m=A-d$. The image of the uniform measure on $\M_A$ under $a\mapsto U_\pi(a)$ is the uniform measure on $\M_d$ if $A+r$ is odd, and on $V_d$ if it is even. The fibre through $a$ is parametrized without repetition by
\[
 a+\pi x^2,\qquad x\in V_m .
\]
\end{lemma}

\begin{proof}
For $v\in V_A$, $U_\pi(v)=0$ if and only if $\pi v$ is a square. Such a square must be divisible by $\pi^2$, so $v=\pi x^2$ with $r+2\deg x<A$ for $x\ne0$. This is precisely $x\in V_m$. The image therefore has size $q^d$, and inspection of the top term in $(\pi a)'$ puts it in the asserted set of that cardinality.
\end{proof}

On this fibre consider two rows
\begin{equation}\label{eq:two-rows}
 H_i(x)=s_i^2Q_i(a+\pi x^2)+h_i,\qquad
 D_i=s_iQ_i U_\pi(a)+U_\pi(Q_i h_i)\quad(i=1,2),
\end{equation}
where $s_i,Q_i$ are monic, $Q_i$ is squarefree, $(Q_i,\pi)=1$ and $(s_iQ_i,h_i)=1$. We write $\pi Q_i H_i(0)=U_i^2+TD_i^2$, as is justified by differentiation, so identically in $x$,
\begin{equation}\label{eq:normalization}
 \pi Q_i H_i(x)=(U_i+c_i x)^2+TD_i^2,\qquad c_i=\pi s_i Q_i .
\end{equation}
If $\pi\nmid D_i$, then $\pi\nmid H_i(x)$ for every $x$, since $\pi\mid H_i(x)$ would make $\pi^2$ divide the left side and hence also its derivative $D_i^2$. We always have $(Q_i,H_i(x))=1$, so multiplying by $\pi Q_i$ changes $\mu$ only by the sign $-\mu(Q_i)$. The same sign will work after division by any square dividing $H_i(x)$.

\begin{lemma}[Two prescribed squares]\label{lem:cuts}
In \eqref{eq:two-rows} suppose $D_i$ is monic, $\pi\nmid D_i$, $\deg (D_i)_{\mathrm{full}}\le \Theta$ and $\deg(\pi Q_i H_i(x))=2\deg D_i+1$ on $V_m$. Let $P_i\in\I_{t_i}$ satisfy $P_i\parallel D_i$ and $P_1\nmid D_2$. Let $\vartheta(x)$ be a complex function of absolute value at most $1$ depending only on $x\bmod C$, where $C$ is monic. Assume $P_1\nmid c_1 C$, $t_1>1$, $0\le L<\min(t_1,t_2)$ and $1\le J\le t_1$. We put
\[
 m_*=\min(m,2t_1),\qquad
 m_0=m_*-2L-\deg C-2-4\Theta.
\]
If
\begin{equation}\label{eq:slice-budgets}
 m_0\ge J+\max\{t_1,t_2,\deg D_1-t_1,\deg D_2-t_2\},
\end{equation}
then for any monic $e_1,e_2$ of degree at most $L$,
\begin{equation}\label{eq:slice}
 \left|\frac1{q^m}
  \sum_{\substack{x\in V_m\\ e_i^2\mid H_i(x)\ (i=1,2)}}\!
   \vartheta(x)\prod_{i=1}^2\mu\left(\frac{H_i(x)}{e_i^2}\right)\right|
 \le \left(33q^{-J/2}+511q^{-J}\right)^{1/512}.
\end{equation}
\end{lemma}

\begin{proof}
We partition $V_m$ into translates of $V_{m_*}$, absorbing the translation into $a$ and the weight. In particular neither $D_i$ changes. If the divisibility conditions have a solution $x_0$ in the translated coordinates, then $(e_i,\pi s_i Q_i)=1$. Subtracting $H_i(x_0)$ and using $x^2-x_0^2=(x-x_0)^2$ gives
\[
 e_i^2\mid H_i(x)\ \Longleftrightarrow\ x\equiv x_0\bmod e_i .
\]
Moreover $e_i^2$ divides the derivative of $\pi Q_i H_i(x_0)$, so $e_i\mid D_i$. From \eqref{eq:normalization} we now get $e_i\mid U_i+c_i x_0$, and we need both divisibilities to divide the row by $e_i^2$.

We split further into residue classes modulo $E=[e_1,e_2]C$, taking a representative $x_0$ in each nonempty class compatible with both conditions. Then $\vartheta$ is constant. The substitution $x=x_0+Ey$ leaves $y\in V_{m_*-\deg E}$ free, and \eqref{eq:normalization} becomes
\[
 \pi Q_i\frac{H_i(x)}{e_i^2}
 =\left(\frac{U_i+c_i x_0}{e_i}+c_i\frac E{e_i}y\right)^2
     +T\left(\frac{D_i}{e_i}\right)^2 .
\]
The degree on the left is $2\deg(D_i/e_i)+1$, so the first coordinate has degree at most $\deg(D_i/e_i)$. The marks survive as simple factors since $\deg e_i<t_i$. Dividing the conductors cannot increase their squarefull parts, so the new freezing modulus
\[
 R_0=T^2\prod_{i=1}^2\big((D_i/e_i)_{\mathrm{full}}\big)^2
\]
has degree at most $2+4\Theta$. We apply Lemma~\ref{lem:threebin} to the rows $D_i/e_i$ with slopes $c_iE/e_i$, with this $R_0$ and with $m_*-\deg E$ in place of $m$, and we check its hypotheses. Since $\deg E\le2L+\deg C$, the remaining dimension $m_1=m_*-\deg E-\deg R_0$ satisfies $m_0\le m_1\le m_*\le2t_1$; in particular $\deg R_0\le m_*-\deg E$. By \eqref{eq:slice-budgets} we get $m_1-t_1\ge J$, so $t_1\le m_1$, and also $t_2+J\le m_1$ and $\deg(D_i/e_i)+J\le\deg D_i+J\le m_0+t_i\le m_1+t_i$. The condition $J\le t_1$ is assumed. Since $\deg e_i\le L<t_i$, the prime $P_i$ does not divide $e_i$, so $P_i\parallel D_i/e_i$ and $P_1\nmid D_2/e_2$. Next, $c_1E/e_1=c_1C\cdot[e_1,e_2]/e_1$. Here $P_1\nmid c_1C$ by assumption, and $[e_1,e_2]/e_1$ divides $e_2$, whose degree is less than $t_1$, so $P_1\nmid c_1E/e_1$. Finally $P_1\ne T$ because $t_1>1$, $P_1$ is simple in $D_1/e_1$ and does not divide $D_2/e_2$, so $P_1\nmid R_0$. Condition \eqref{tb:freeze} holds by the definition of $R_0$. Lemma~\ref{lem:threebin} and $m_1-t_1\ge J$ now give \eqref{eq:slice} on each class, even with its own normalization. The masses of the classes under the original measure sum to at most $1$, so the same bound holds with the stated denominator.
\end{proof}

\subsection{Two estimates for exceptional sets}
\label{sec:except}

\begin{lemma}\label{lem:apfull}
Let $W$ be uniform on $V_d$, and let $D(W)=aW+b$ be monic of degree at most $d+B$ throughout this box. Assume $0\ne a$, $\deg a\le B\le d$ and $\deg(a,b)\le J$, where $(a,b)$ denotes the monic greatest common divisor. Then for $\Theta\ge0$,
\begin{equation}\label{eq:full}
 \Pp\big(\deg D(W)_{\mathrm{full}}>2J+\Theta\big)
 \ll_q q^{-\Theta/2}+q^{-(d-B)/2}.
\end{equation}
\end{lemma}
\begin{proof}
For nonzero $G,F$, prime by prime we have
\[
 \deg(GF)_{\mathrm{full}}\le2\deg G+\deg F_{\mathrm{full}}.
\]
Indeed a prime occurring just once in $F$ enters the squarefull part of $GF$ only if it also divides $G$. Dividing out $G=(a,b)$ therefore leaves the problem of a squarefull divisor of degree $>\Theta$ in a primitive affine row. Any such divisor $E$ is coprime to $a/G$, so its divisibility imposes one residue on $W\bmod E$, of probability at most $q^{-\min(\deg E,d)}$.

Every squarefull monic can be written as $U^2V^3$ by removing a cube at each prime of odd exponent. In degree $l$ there are at most
\[
 \sum_{2i+3j=l}q^{i+j}\le \sum_{k\le l/2,\ k\ge0}q^k\le2q^{l/2},
\]
since $i+j$ determines $i,j$ for fixed $l$. Summing the probability bounds over $\Theta<l\le d$, we obtain $O_q(q^{-\Theta/2})$. For $d<l\le d+B$ we instead sum $2q^{l/2-d}$, giving the second term of \eqref{eq:full}.
\end{proof}

\begin{lemma}\label{lem:lambdatail}
For $F\ne0$ and $L\ge0$ define
\[
 \lambda_{\le L}(F)=\sum_{\substack{e^2\mid F\\\deg e\le L}}\mu(F/e^2).
\]
Then $|\lambda_{\le L}(F)|\le1$. Let $a\in\M_A$ be uniform, $(b,h)=1$, $b\ne0$, and assume $0\ne ba+h$ has degree at most $N+1$ throughout. Then
\begin{equation}\label{eq:lambdatail}
 \Av_a |\lambda(ba+h)-\lambda_{\le L}(ba+h)|
 \ll_q q^{-L}+q^{\lfloor(N+1)/2\rfloor-A}.
\end{equation}
\end{lemma}
\begin{proof}
If $F=e_0^2 F_0$ with $e_0$ monic and $F_0$ squarefree, the only nonzero summand in the full expansion is $\mu(F_0)=\lambda(F)$. The absolute difference in \eqref{eq:lambdatail} therefore counts an event. If $e^2\mid ba+h$, necessarily $(e,b)=1$, and the proportion for this $e$ of degree $j$ is at most $q^{-\min(2j,A)}$. The union bound is
\[
 \sum_{L<j\le A/2}q^{-j}+
       \sum_{A/2<j\le(N+1)/2}q^{j-A},
\]
and we obtain the result. In particular the loss in truncating a product of two Liouville values is bounded by the sum of the two losses, since each truncated value has absolute value at most $1$.
\end{proof}

\section{The one-third range for bilinear sums}\label{sec:third}
\subsection{Marking the two conductors}
\label{sec:marked}
We shall also apply the next argument after removing a common factor from the short polynomial and the shift. We therefore work in the slightly enlarged range $N=A+B=3B+g\le5B$, with $g\ge2^{25}$ and $g\ge\lfloor\sqrt N\rfloor$. For the time being we suppose that an upper shift of degree $N+1$ is monic. Put

\begin{equation}\label{eq:param}
 \begin{gathered}
 J=\lfloor g/400\rfloor,\qquad L=\lfloor g/2^{25}\rfloor,\qquad
 t=B+\lfloor 3g/20\rfloor,\\
 r\in\{\lfloor g/20\rfloor,\lfloor g/20\rfloor+1\},\qquad d=\lfloor(A+r)/2\rfloor.
 \end{gathered}
\end{equation}
The constants in \eqref{eq:param} are not optimised. We chose them so that the margins verified in the proof of Lemma~\ref{lem:marked} hold; in particular $J\ge3072L$ makes $q^{2L}(q^{-J/2})^{1/512}\le q^{-L}$ after the $512$th root of Lemma~\ref{lem:threebin}. We choose the parity of $r$ so that $A+r$ is odd for $\deg h<N$ and even for $\deg h=N+1$. We fix $s\in\M_j$, $j\le J$, $(s,h)=1$, and write $B_s=B-2j$. For $\pi\in\I_r$ let $U_\pi(a)$ be the unique polynomial satisfying $U_\pi(a)^2=(\pi a)'$. For $Q\in\M_{B_s}$ put
\[
 H_Q(a)=a s^2 Q+h,\qquad
 C_{\pi,Q}(a)=sQ U_\pi(a)+U_\pi(Qh),\qquad
 Z_{\pi,Q}(a)=\sum_{P\in\I_t}\one_{P\mid C_{\pi,Q}(a)}.
\]
We have $C_{\pi,Q}(a)^2=(\pi Q H_Q(a))'$. Our parity choice makes $\deg(\pi QH_Q(a))=2(d+j+B_s)+1$ in both cases, so $C_{\pi,Q}$ is monic of degree $d+j+B_s\le d+B<3t$ and $0\le Z_{\pi,Q}\le2$.

\begin{lemma}[Marked pair estimate]\label{lem:marked}
With these parameters let $Q,R\in\M_{B_s}$ be distinct and squarefree, with $(QR,\pi h)=1$. Then
\begin{equation}\label{eq:marked}
 \left|\Av_{a\in\M_A} Z_{\pi,Q}(a)Z_{\pi,R}(a)f(H_Q(a))f(H_R(a))\right|
 \ll_q (N+1)q^{-L}.
\end{equation}
\end{lemma}

\begin{proof}
We write $Q_1=Q$, $Q_2=R$ and put $W=U_\pi(a)$. By Lemma~\ref{lem:axis} the two conductors
\[
 D_i(W)=sQ_iW+U_\pi(Q_ih)
\]
are affine functions on a uniform translate of $V_d$. In particular the marks are constant on the entire fibre of $W$. This permits us to estimate an exceptional set in $W$ before doing any signed summation.

At each prime $\mathfrak p\mid Q_i$ we have $(\pi Q_i h)'\equiv\pi h Q_i'\not\equiv0\bmod \mathfrak p$, since $Q_i$ is squarefree and $(Q_i,\pi h)=1$. Hence
\begin{equation}\label{eq:reduced}
 (Q_i,U_\pi(Q_i h))=1,\qquad
 (sQ_i,U_\pi(Q_i h))\mid s .
\end{equation}
Since translating $W$ does not change the latter greatest common divisor, Lemma~\ref{lem:apfull} with $\Theta=2J$ and $d-B\ge2J$ gives probability $O_q(q^{-J})$ for $\deg(D_i)_{\mathrm{full}}>4J$. Also $\pi\nmid sQ_i$ since $j<r$ and $\pi\nmid Q_i$, and as $r\le d$, the probability of $\pi\mid D_i$ is exactly $q^{-r}$.

A common mark must divide
\begin{equation}\label{eq:collision}
 Q_2D_1-Q_1D_2=Q_2 U_\pi(Q_1h)-Q_1 U_\pi(Q_2h).
\end{equation}
The right side is nonzero by \eqref{eq:reduced}, since the two reduced fractions would otherwise have identical monic denominators. It has degree at most $B_s+d+B<4t$, and hence at most three distinct degree-$t$ prime divisors. Each such prime is coprime to $sQ_1$, whose degree is $B-j<t$, and occurs in $D_1$ with probability $q^{-t}$ since $d\ge t$. Thus the union of the three types of exceptional events has probability
\begin{equation}\label{eq:exceptional}
 \ll_q q^{-J}+q^{-r}+q^{-t}\ll_q q^{-J}.
\end{equation}
We have not used any independence between the two rows.

Outside this union we expand the weight as a sum over pairs of marks,
\[
 Z_{\pi,Q}(a)Z_{\pi,R}(a)=\sum_{P_1,P_2\in\I_t}\one_{P_1\mid D_1}\one_{P_2\mid D_2}.
\]
Each indicator is constant on the fibre of $W$. Since $\deg D_i=d+j+B_s<3t$, each row has at most two prime divisors of degree $t$, so on each fibre at most $4$ pairs $(P_1,P_2)$ contribute. We bound the contribution of each such pair on each remaining fibre and then multiply by $4$. Fix a pair with $P_i\mid D_i$. Since $4J<t$, both marks occur simply, and $P_1\nmid D_2$ because the fibre has no common mark. The data now satisfy Lemma~\ref{lem:cuts} with $Q_1=Q$, $Q_2=R$, the constant weight $\vartheta=1$, the modulus $C$ of Lemma~\ref{lem:cuts} equal to $1$, $s_i=s$, $h_i=h$, $\Theta=4J$, $t_i=t$ and $m=A-d$, and with its parameters $J$ and $L$ equal to the present values $\lfloor g/400\rfloor$ and $\lfloor g/2^{25}\rfloor$ from \eqref{eq:param}. The short factor $R$ enters that lemma only as $Q_2$, and the freezing modulus $R_0$ in its proof is a different polynomial. To check the dimension, note that $g\le2B$ and
\[
 d=B+\frac{21g}{40}+O(1),\qquad
 m=B+\frac{19g}{40}+O(1),\qquad t=B+\frac{3g}{20}+O(1).
\]
As the rounding error in each of these three equalities has absolute value at most $1$, we have $m\le2t$, $m-t\ge13g/40-2$ and $m+t-(d+B)\ge g/10-3$. Even the last, smaller margin exceeds $2L+2+16J+J$, so these inequalities verify \eqref{eq:slice-budgets}. As $P_1$ has degree greater than both $r$ and $\deg(sQ_1)$, it does not divide $c_1=\pi sQ_1$. The degree condition in \eqref{eq:normalization} holds everywhere on the fibre by our choice of parity.

In the M\"obius case take $e_1=e_2=1$. In the Liouville case first truncate both expansions at degree $L$ on the entire monic layer. The factor $Z_{\pi,Q}Z_{\pi,R}$ is bounded by $4$, so Lemma~\ref{lem:lambdatail} bounds the cost by $O_q(q^{-L})$, since $A-(N+1)/2=(B+g-1)/2\ge L$. The truncated values are bounded by one even on exceptional fibres, and on each remaining fibre we apply \eqref{eq:slice} separately for each of the at most $4$ pairs of marks and each of the at most $4q^{2L}$ pairs $e_1,e_2$. The resulting bound in either case is
\[
 \ll_q q^{-L}+q^{-J}
   +q^{2L}\big(33q^{-J/2}+511q^{-J}\big)^{1/512}
 \ll_q q^{-L},
\]
where $J\ge3072L$. We have proved \eqref{eq:marked}. In fact the proof gives the bound $\ll_q q^{-L}$; we keep the factor $N+1$ in \eqref{eq:marked} so that the statement agrees with the formal statement, whose bound contains a factor $1+B\le N+1$.
\end{proof}

\subsection{A matrix of residue conditions}
We now remove the marks. We write $p=I_t/q^t$. For fixed $\pi$ replace $Z_{\pi,Q}$ by the constant $p$ whenever $Q$ fails to be squarefree or $(Q,\pi h)\ne1$. The resulting matrix $Z_\pi(U,Q)$ has $q^{B_s}$ columns and $q^d$ rows. The rows are indexed by $U=U_\pi(a)$, which is uniform on $\M_d$ or $V_d$ according to Lemma~\ref{lem:axis}. This convention keeps the column set independent of $\pi$. In a column where the counts have been left unchanged, each $P\in\I_t$ prescribes one residue of $U$ since $\deg(sQ)<t$. As $d\ge t$, the proportion for each $P$ is exactly $q^{-t}$, so every column has mean $p$, including the columns just replaced.

\begin{lemma}\label{lem:operator}
In counting measure on both indices the centred matrix $Y_\pi=Z_\pi-p$ satisfies
\[
 \|Y_\pi\|_{\rm op}^2\ll q^{2t}/t .
\]
\end{lemma}
\begin{proof}
For an unchanged column the condition modulo $P\in\I_t$ is
\[
 U\equiv w_Q(P)=-U_\pi(Qh)/(sQ)\pmod P.
\]
Let $\widehat k_P$ be the additive character group of $k_P$. On unchanged columns write $Y_\pi=q^{-t}AB$, where the common index of the factors is $(P,\chi)$ with $P\in\I_t$ and $1\ne\chi\in\widehat k_P$, and
\[
 A_{U,(P,\chi)}=\chi(U\bmod P),\qquad
 B_{(P,\chi),Q}=\overline{\chi(w_Q(P))}.
\]
This is the orthogonality relation for the additive characters of $k_P$ (see \cite[Chapter~5]{LidlNiederreiter1997}) with the trivial summand removed. We first extend the rows of $A$ to $V_{2t}$, which is possible since $d<2t$. Each column has squared norm $q^{2t}$, and columns at different primes are orthogonal because $V_{2t}$ is a complete residue system modulo their product. At a single prime we obtain orthogonality by reduction modulo that prime. Deleting rows only decreases the operator norm, so $\|A\|_{\rm op}\le q^t$ and $\|Y_\pi\|_{\rm op}^2\le\|B^*B\|_{\rm op}$. Restoring any zero columns does not affect this bound.

We still have to estimate the Gram matrix of the phases at $w_Q(P)$. Its $(Q,R)$ entry for unchanged columns is
\[
 q^t\#\{P\in\I_t:w_Q(P)=w_R(P)\}-I_t.
\]
Since $(\pi Qh)'\equiv\pi h Q'\pmod Q$, we have $(U_\pi(Qh),Q)=1$. Thus for $Q\ne R$ the polynomial $R U_\pi(Qh)-Q U_\pi(Rh)$ is nonzero. Its degree is at most $B_s+d+B<4t$, so the displayed count is at most three. Diagonal entries are bounded by $q^t I_t$, and absolute row sums by $q^t I_t+4q^{B_s+t}\ll q^{2t}/t$ since $t-B_s\ge\lfloor3g/20\rfloor$ and $N<(g+1)^2$. The row-sum bound proves the lemma.
\end{proof}

\subsection{Averaging over two derivative coordinates}
We put $X=q^d$, $M=q^{B_s}$ and
\[
 E_\pi(a,Q,R)=Z_\pi(U_\pi(a),Q) Z_\pi(U_\pi(a),R)-p^2.
\]
For distinct $\pi,\tau\in\I_r$, the map $a\mapsto(U_\pi(a),U_\tau(a))$ on $\M_A$ is injective, since a nonzero difference in both kernels would make $\pi/\tau$ a square in $\Fq(T)$. The image, after translation, is an $\Ftwo$-linear subspace projecting onto both factors. It is a disjoint union of $K=q^{2d-A}\le q^r$ products of matched cells of size $X/K$ on each side. To see this, quotient each factor by its intersection with the image along the corresponding coordinate axis. The image in the product of the quotients is the graph of an isomorphism. Each original cell is a coset, and the two coordinates are independent and uniform given the matched pair.

On a cell $C$ the matrix of conditional means of $E_\pi$ is
\[
 \frac KX\big(Y_C^* Z_C+p\,\mathbf J_C^* Y_C\big),
\]
where subscripts denote row restriction and $\mathbf J_C$ has all entries one. By Lemma~\ref{lem:operator} and $0\le Z_\pi\le2$, the mean square of these entries over cells and pairs of columns is
\[
 \ll\frac{K\|Y_\pi\|_{\rm op}^2}{M^2 X^2}
 \left(\sum_C\|Z_C\|_{\rm HS}^2+p^2XM\right)
 \ll \frac{q^{2t} Kp}{tXM}.
\]
Here $\|\cdot\|_{\rm HS}$ is the Hilbert--Schmidt norm and $\sum Z_\pi^2\le2pXM$. Conditional independence followed by Cauchy--Schwarz gives the same bound for $|\Av_{a,Q,R} E_\pi E_\tau|$, while for $\pi=\tau$ we use $|E_\pi|\le4$. Since $K\le q^r$, and since $p\ge1/(2t)$ by \eqref{eq:pi} gives $p/t\le8p^4t^2$, we obtain
\begin{equation}\label{eq:cov}
 \Av_{a,Q,R}\left|\Av_{\pi\in\I_r}E_\pi\right|^2
 \ll I_r^{-1}+p^4 t^2 q^{2t+r-d-B_s}.
\end{equation}
The saving is uniform since $2t+r-d-B_s\le-g/10$ for large $g$. This is where we use the excess $A-2B$.

Suppose $|\gamma(Q)|\le1$ with $\gamma$ supported on squarefree $Q$ coprime to $h$, and set $F_Q(a)=f(as^2Q+h)$ and $S=\Av_{a,Q}\alpha(a)\gamma(Q) F_Q(a)$. Cauchy--Schwarz in the long variable gives
\[
 p^2 |S|^2\le
 \Av_{a,Q,R}\gamma(Q)\overline{\gamma(R)}F_Q(a)F_R(a)\,p^2 .
\]
We replace the last $p^2$ by $\Av_\pi Z_\pi(U_\pi(a),Q)Z_\pi(U_\pi(a),R)$. Because the remaining factor has modulus at most one, the error is at most the square root of \eqref{eq:cov}. For each $\pi$, the proportion of pairs with $Q=R$ or $\pi\mid QR$ is at most $q^{-B_s}+2q^{-r}$. All other pairs on the support of $\gamma$ use the original two marked columns, to which Lemma~\ref{lem:marked} applies after taking the average over $a$ first. We have proved
\[
 p^2|S|^2\ll_q (N+1)q^{-L}+q^{-B_s}+q^{-r}
       +I_r^{-1/2}+p^2t q^{(2t+r-d-B_s)/2}.
\]
Since $p^{-1}\le2t$, $I_r^{-1}\le2r q^{-r}$, $B_s,r\ge2L$ and $2t+r-d-B_s\le-g/10$, we conclude that

\begin{equation}\label{eq:core}
 \left|\Av_{a\in\M_A,Q\in\M_{B_s}}\alpha(a)\gamma(Q) f(as^2Q+h)\right|
 \ll_q (N+1)^3 q^{-L/2}.
\end{equation}

\section{Shorter factors and the diagonal term}\label{sec:short}

For the range $1\le B\le2N/9$ we establish the following estimate, with the shifts and weights of Theorem~\ref{th:II},
\begin{equation}\label{eq:quarter}
 |\Sh_f(A,B;h)|\le q^{-B/2}+q^{-c_0N}
\end{equation}
for $N$ sufficiently large, with $c_0=c_0(q)>0$. The range $B\le2N/9$ lies in the case $\varepsilon=1/36$ of $B\le(1/4-\varepsilon)n$ with $n=\deg(ab+h)\ge N$, the form used in the formalisation. We need the coefficient $1$ in the first term even when $B$ is bounded.

\subsection{Two marked factors when the short degree is small}
\label{nb:small}

For the proof of \eqref{eq:quarter} we write $n=\deg(ab+h)$, which can take one of the two values $N$ and $N+1$. In the latter case let $v$ be the inverse leading coefficient of $h$. The substitutions
\[
 a\mapsto v^{-A}a(vT),\qquad b\mapsto v^{-B}b(vT),\qquad
 h\mapsto v^{-N}h(vT)
\]
make the upper shift monic. They permute the two monic layers and preserve factorization up to units, so we can transport the weights along these permutations.

We choose $r=2\lfloor n/80000\rfloor+\iota$, where $\iota\in\{0,1\}$ makes $A+r$ odd when $\deg h<N$ and even when $\deg h=N+1$. Throughout the proof of \eqref{eq:quarter} take
\[
 d=\lfloor(A+r)/2\rfloor,\quad m=A-d,\quad
 J=4r,\quad \Theta=5r,\quad L=\lfloor r/2^{20}\rfloor .
\]
For large $N$ we have $n/80000\le r\le n/20000$. As in Section~\ref{sec:third}, these constants are not optimised; they only have to satisfy \eqref{nb:room} below and $J\ge3072L$, so that $q^{2L}(q^{-J/2})^{1/512}\le q^{-L}$ after the $512$th root in Lemma~\ref{lem:threebin}. We give the details of the reduction for a general short variable, since merely restricting to squarefree $b$ coprime to $h$ would lose the diagonal term when $B$ is bounded.

We write $u=(b,h)$, $b=u s^2Q$ with $Q$ squarefree, and $h=u h_0$. For any integer $\kappa\ge0$,
\begin{equation}\label{eq:nb:tails}
 \Pp_{b\in\M_B}\big(\deg s>\kappa\ \text{or}\ \deg u>\kappa\big)
 \ll_q q^{-\kappa}+q^{-\kappa/4}\exp\big(O_q((N+1)^{1/4})\big).
\end{equation}
Indeed $s^2\mid b$, so the first event costs at most $\sum_{j>\kappa}q^{-j}$. For the second event, sum the probabilities of $e\mid b$ over divisors $e\mid h$ of degree greater than $\kappa$. This costs at most $q^{-\kappa/4}\sum_{e\mid h}q^{-3\deg e/4}$, where the logarithm of the last sum is $O_q(\sum_{P\mid h}q^{-3\deg P/4})$. Up to degree $\lfloor\log_q(N+1)\rfloor$ use at most $q^j$ primes of degree $j$, and above this degree use at most $N+1$ prime divisors altogether. We shall take $\kappa=r$ and call the remaining $b$ admissible in this proof.

We fix two distinct admissible slopes $b_i=u_i s_i^2Q_i$, $h=u_i h_i$, for $i=1,2$. We write $U_\pi(F)^2=(\pi F)'$ as before and set
\[
 H_i(a)=s_i^2Q_i a+h_i,\qquad
 D_i=s_i Q_i U_\pi(a)+U_\pi(Q_i h_i),\qquad
 C_i=b_iU_\pi(a)+U_\pi(b_i h)=u_i s_iD_i.
\]
In particular $D_i^2=(\pi Q_iH_i)'$. The two possible degrees of $H_i$ are $A+B-\deg u_i$ and $A+B+1-\deg u_i$, respectively. In either case $\pi Q_iH_i$ is monic of odd degree $2(d+B-\deg u_i-\deg s_i)+1$, so $D_i$ is monic of degree $d+B-\deg u_i-\deg s_i$ and $\deg C_i=d+B$.

For each pair we retain the primes $\pi\in\I_r$ for which $\pi\nmid b_1b_2$ and
\begin{equation}\label{nb:cross}
 \Delta_\pi(b_1,b_2)
 =b_2 U_\pi(b_1h)+b_1 U_\pi(b_2h)
 =U_\pi(b_1b_2(b_1+b_2)h)\ne0 .
\end{equation}
We obtain the identity from additivity and $U_\pi(c^2 F)=cU_\pi(F)$. At most $2B/r+1$ primes are omitted, since the nonzero polynomial $b_1b_2(b_1+b_2)h$ can become a square on multiplication by at most one prime, as is seen by comparing the parities of the valuations.

We choose the two degrees according to the size of the short variable,
\begin{equation}\label{nb:degrees}
 (t_1,t_2)=
 \begin{cases}
  (\lceil m/2\rceil,\lfloor m/3\rfloor),&20B\le n,\\
  (t,t),\quad t=\max(\lceil A/4\rceil,B+160r),&20B>n .
 \end{cases}
\end{equation}
In both cases $B+100r\le t_i\le d$, $m\le2t_1$ and
\begin{equation}\label{nb:room}
 \max_{i=1,2}\{t_i,d+B-t_i\}+J+2L+2r+2+4\Theta\le m .
\end{equation}
For the first line use $m\ge(A-r)/2$, $A\ge 19n/20-1$ and $d-m\le r$. For the second line, $A\ge7N/9$ and $A-2B\ge N/3$ give $m-t\ge100r$, while $t-B\ge160r$ gives $m-(d+B-t)\ge159r$. These inequalities hold for all sufficiently large $N$.

For a short variable $b$ define the unmodified count
\[
 Z_{\pi,t}(a,b)=\sum_{P\in\I_t}\one_{P\mid b U_\pi(a)+U_\pi(bh)} .
\]
Since $t_i>B$, the marks on $C_i$ and $D_i$ coincide. The counts at $t_i$ are at most $3$: we have $d+B\le m+t_i-J$ by \eqref{nb:room}, and $m\le3t_i+2$ in both cases of \eqref{nb:degrees}, so $\deg C_i=d+B<4t_i$. We claim that on every retained axis
\begin{equation}\label{nb:pair}
 \left|\Av_a\prod_{i=1}^2 \big(Z_{\pi,t_i}(a,b_i)f(ab_i+h)\big)\right|\ll_q q^{-L}.
\end{equation}

By Lemma~\ref{lem:axis}, $U_\pi(a)$ is uniform on a translate of $V_d$. The gcd of $s_iQ_i$ and $U_\pi(Q_i h_i)$ divides $s_i$, since $(Q_i,\pi h_i)=1$ and $Q_i$ is squarefree. At a prime of $Q_i$ the derivative $(\pi Q_i h_i)'$ reduces to $\pi Q_i'h_i\ne0$. Lemma~\ref{lem:apfull}, with gcd degree at most $r$ and excess $3r$, bounds the probability of a squarefull part of degree greater than $5r$ by $O_q(q^{-3r/2}+q^{-(d-B)/2})$. Also $\pi\mid D_i$ costs $q^{-r}$ since $\pi\nmid s_iQ_i$, and finally a degree-$t_1$ prime dividing both rows divides \eqref{nb:cross}. There are $O(1)$ candidates by the degree bound $(r+3B+n)/(2t_1)$, and each hits the first row with probability $q^{-t_1}$. The bounded counts allow us to discard all these events at cost $O_q(q^{-r})$.

On any remaining fibre we expand
\[
 \prod_{i=1}^2Z_{\pi,t_i}(a,b_i)=\sum_{P_1\in\I_{t_1},\,P_2\in\I_{t_2}}\one_{P_1\mid C_1}\one_{P_2\mid C_2}.
\]
The indicators are constant on the fibre, and at most $9$ pairs $(P_1,P_2)$ contribute since each count is at most $3$. We bound the contribution of each such pair and multiply by $9$. Fix a pair with $P_i\mid C_i$, so that also $P_i\mid D_i$. Both primes have multiplicity $1$ since $2t_i>5r$, and the first divides neither the second row nor $\pi s_1Q_1u_1u_2$. The counts are constant on varying $a=a_0+\pi x^2$, $x\in V_m$. For $\mu$ use
\[
 \mu(ab_i+h)=\mu(u_i)\mu(H_i(a))\one_{(u_i,H_i(a))=1}.
\]
The two indicators together depend only on $x\bmod u_1u_2$, so we apply Lemma~\ref{lem:cuts} with $C=u_1u_2$, which has degree at most $2r$, with both square divisors equal to $1$, and with its parameters $J$, $\Theta$ and $L$ equal to the present values $4r$, $5r$ and $\lfloor r/2^{20}\rfloor$. For $\lambda$ pull out the constants $\lambda(u_i)$ and truncate the two square-divisor expansions at degree $L$. Since $(s_i^2Q_i,h_i)=1$, Lemma~\ref{lem:lambdatail} gives an error $O_q(q^{-L}+q^{\lfloor(N+1)/2\rfloor-A})$ in the full average, also with the bounded counts. Each truncation has absolute value at most $1$, since only one square divisor can give a nonzero M\"obius value. By \eqref{nb:room} we can apply Lemma~\ref{lem:cuts} to each of the at most $9$ pairs of marks, and in the Liouville case to each of the at most $4q^{2L}$ pairs $e_1,e_2$. Their total contribution on a good fibre is
\[
 \ll q^{2L}\big(33q^{-J/2}+511q^{-J}\big)^{1/512}\ll q^{-L}.
\]
We have thus proved \eqref{nb:pair} for both functions.

We suppose first that $20B\le n$. For the retained axes $\pi$ we put $\Pi_\pi=\prod_i Z_{\pi,t_i}(a,b_i)$ and $\rho=\prod_i I_{t_i}q^{-t_i}$. For a distinct retained $\tau$, translation by $\tau x^2$, $x\in V_m$, leaves $\Pi_\tau$ fixed and changes $C_i$ by $b_i U_\pi(\tau)x$. The coefficient of $x$ is invertible at every possible mark, since $U_\pi(\tau)$ is nonzero of degree less than $r$. The marks have different degrees and $t_1+t_2\le m$. By the Chinese remainder theorem we therefore obtain the translated mean $\rho$ for every $a$. In particular
\[
 \Av_a \Pi_\pi=\rho,\qquad \Av_a \Pi_\pi \Pi_\tau=\rho^2.
\]
There are $\gg I_r$ retained axes by \eqref{eq:pi}, so the mean square of their average of $\Pi_\pi-\rho$ is $O(1/I_r)$. Applying Cauchy--Schwarz to this error and \eqref{nb:pair} to the marked term gives
\[
 \left|\Av_a f(ab_1+h) f(ab_2+h)\right|
 \ll_q \rho^{-1}(q^{-L}+I_r^{-1/2})\ll_q N^2q^{-L}.
\]
Cauchy--Schwarz in the original long variable bounds $|\Sh_f|^2$ by the mean over $b_1,b_2$ of the absolute value on the left, since the complex short weights enter as $\beta(b_1)\overline{\beta(b_2)}$. The diagonal costs at most $q^{-B}$, and the excluded slopes cost $O_q(q^{-cN})$ by \eqref{eq:nb:tails} for some $c>0$. Taking square roots, we obtain \eqref{eq:quarter} with coefficient $1$ on $q^{-B/2}$.

\subsection{Two residue frequencies in the intermediate range}
\label{nb:wide}

For $n/20<B\le2N/9$ both marks have degree $t$. We keep all slopes in the second moments and impose \eqref{nb:cross} only when estimating a signed pair. We put $p=I_t q^{-t}$, $\ell=(2t-d)_+$ and
\[
 Z_\pi(a,b)=Z_{\pi,t}(a,b),\qquad Y_\pi(a,b)=Z_\pi(a,b)-p .
\]
The unmodified row always has degree $d+B$, since
\[
 (bU_\pi(a)+U_\pi(bh))^2=(\pi b(ab+h))'
\]
and $\pi b(ab+h)$ has odd degree $2(d+B)+1$, independently of any coprimality assumption on $b$. Both functions are therefore bounded on the whole rectangle, and the centred one has mean zero in $a$ for every $b$ since $B<t\le d$. The relevant degree inequality is
\begin{equation}\label{nb:margin}
 r+2\ell+100r\le B .
\end{equation}
Indeed if $t=\lceil A/4\rceil$ then $\ell\le2$. Otherwise, when $\ell>0$, we have $r+2\ell\le4B+640r-A+1$, and $N-4B\ge N/9$.

For $P\in\I_t$ write $w_{\pi,b}(P)=-U_\pi(bh)/b\bmod P$ and let $M_\pi(b,c)$ count the primes for which $w_{\pi,b}(P)=w_{\pi,c}(P)$. They are exactly the degree-$t$ prime divisors of $\Delta_\pi(b,c)$, so $M_\pi\ll1$ unless this polynomial vanishes. In particular for distinct axes and $b\ne c$ at least one of $M_\pi,M_\tau$ is $O(1)$. For a single fixed axis we need also the estimate
\[
 \#\{(b,c)\in\M_B^2:b\ne c,\ \Delta_\pi(b,c)=0\}\le q^{B+o_q(N)} .
\]
We write $b=e \hat b$, $c=e \hat c$ with $e=(b,c)$ of degree $j$. The polynomials $\hat b,\hat c,\hat b+\hat c$ are pairwise coprime. Since $\pi h e^3 \hat b\hat c(\hat b+\hat c)$ is a square, the products of the primes of odd multiplicity in $\hat b$ and in $\hat c$ both divide $\pi he$. Each product therefore has at most $q^{o_q(N)}$ choices, uniformly in $e$, since every nonzero polynomial of degree $O(N)$ has that many monic divisors. For primes up to degree $\lfloor(\log_q N)/2\rfloor$ the logarithm of the divisor count is $O_q(\sqrt N\log N)$, and the total multiplicity at larger primes is $O_q(N/\log N)$. Once the two products are fixed, the remaining squares give at most $q^{B-j}$ choices for the pair. Summation over $e$ proves the estimate. With uniform independent $b,c\in\M_B$ this gives
\begin{equation}\label{nb:hits}
 \Av_{b,c}M_\pi\ll 1+I_t q^{-B+o_q(N)},\qquad
 \Av_{b,c} M_\pi M_\tau\ll I_t+ I_t^2 q^{-B}\quad(\pi\ne\tau).
\end{equation}

We spell out the two applications of Parseval. For a free variable $U$ write
\[
 Y_\pi(U;b)=q^{-t}\sum_{P\in\I_t}
   \sum_{\substack{\chi\in\widehat{\Fq[T]/(P)}\\\chi\ne1}}
       \chi\big(U-w_{\pi,b}(P)\big),
\]
so that $Y_\pi(a,b)=Y_\pi(U_\pi(a);b)$. On any translate of $V_{\max(d,2t)}$ the characters in this expansion are orthogonal, by reduction modulo one or two distinct primes. The mean square on a translate of $V_d$ costs at most $q^\ell$ times the mean square on the enclosing translate. For the pair $(U_\pi(a),U_\tau(a))$ the additional cost is $q^{2d-A}\le q^r$, since the pair map is injective and each coordinate lies in its own translate of $V_d$. A nonzero difference of two values of $a$ in both kernels would make $\pi/\tau$ a square in the rational function field, contrary to the distinctness of $\pi,\tau$. Consequently, for $\pi\ne\tau$,
\begin{align}
 \Av_a\left|\Av_b Y_\pi(a,b)\right|^2
 &\le q^{\ell-t}\Av_{b,c}M_\pi(b,c),\notag\\
 \Av_a\left|\Av_b Y_\pi(a,b)Y_\tau(a,b)\right|^2
 &\le q^{r+2\ell-2t}\Av_{b,c}M_\pi(b,c)M_\tau(b,c).
 \label{nb:parseval}
\end{align}
For instance, after orthogonality in the two free variables the squared coefficients for $P_1,P_2$ have sum bounded by
\[
 q^{-4t}\sum_{\chi_1,\chi_2}
 \left|\Av_b\chi_1(-w_{\pi,b}(P_1))\chi_2(-w_{\tau,b}(P_2))\right|^2 .
\]
Adding the zero frequencies gives an expression which, by orthogonality of additive characters in each of the two residue fields~\cite[Chapter~5]{LidlNiederreiter1997}, equals $q^{-2t}$ times the probability that $b,c$ agree in both residues. This calculation includes $P_1=P_2$ because the two frequency variables range independently. With just one character the factor is $q^{-t}$ and there is one residue test. We have proved \eqref{nb:parseval}.

Combining \eqref{nb:margin}--\eqref{nb:parseval} and $I_t\le q^t$, both second moments are $O_q(q^{-50r})$ for large $N$. On expanding $Z_\pi=p+Y_\pi$ we therefore obtain
\[
 \Av_a\left|\Av_b Z_\pi(a,b)Z_\tau(a,b)-p^2\right|^2
 \ll_q q^{-50r}\qquad(\pi\ne\tau).
\]
We put $\Xi(a,b,c)=\Av_\pi Z_\pi(a,b)Z_\pi(a,c)$, where all axes of degree $r$ enter. Since $\Av_{a,b,c}\Xi=\Av_{a,\pi}(\Av_b Z_\pi)^2\ge p^2$, interchanging the order of the averages gives
\[
 \Av_{a,b,c}|\Xi-p^2|^2
 \le \Av_{\pi,\tau,a}(\Av_b Z_\pi(a,b)Z_\tau(a,b))^2-p^4
 \ll_q I_r^{-1}+q^{-25r}.
\]
Here the diagonal $\pi=\tau$ uses boundedness, and Cauchy--Schwarz bounds the term linear in the error for $\pi\ne\tau$.

Finally we apply Cauchy--Schwarz in $a$ to $p\Sh_f$, and in the resulting pair sum we replace $p^2$ by $\Xi$, with error $O_q(I_r^{-1/2}+q^{-25r/2})$ by the preceding estimate. After taking the absolute value of the average in $a$ for each $\pi,b,c$, the terms with $b=c$ cost $O(q^{-B})$, the discarded slopes cost $O_q(q^{-cN})$ by \eqref{eq:nb:tails}, and the omitted axes for each remaining pair cost $O((2B/r+1)/I_r)$. All other terms satisfy \eqref{nb:pair}. These errors are exponentially small in $N$, since $20B>n$ and $r,L$ grow linearly with $N$. Dividing by $p^2\ge(2t)^{-2}$ and taking square roots proves \eqref{eq:quarter} in the remaining range.

\subsection{Removing the coprimality and squarefree conditions}
\begin{proof}[Proof of Theorem~\ref{th:II}]
By \eqref{eq:quarter} we may assume $9B\ge2N$. For $\deg h=N+1$ replace $a(T),b(T),h(T)$ by $v^{-A}a(vT),v^{-B}b(vT),v^{-N}h(vT)$, respectively, where $v$ is the inverse leading coefficient of $h$. This makes the shift monic and preserves the averages after transporting the weights.

We write $b=u s^2 Q$ with $u=(b,h)$ and $Q$ squarefree, and put $\kappa=\lfloor g/2^{35}\rfloor$. Throughout this proof $L=\lfloor g/2^{25}\rfloor$, so that $\kappa=\lfloor L/1024\rfloor$. Each application of \eqref{eq:core} below has gap $g_u\ge g$ and degree $N_u\le N$, so its parameter $\lfloor g_u/2^{25}\rfloor$ is at least $L$, and since the bound in \eqref{eq:core} decreases in that parameter and increases in $N$, it is at most $(N+1)^3q^{-L/2}$ up to the implied constant. By \eqref{eq:nb:tails} the proportion for which $\deg s>\kappa$ or $\deg u>\kappa$ is $O_q(q^{-c_1 g})$ for some $c_1>0$. Indeed $\kappa\ge g/2^{35}-1$, while $(N+1)^{1/4}=o(g)$ uniformly for the stated gaps.

We fix $u,s$ with $e=\deg u\le \kappa$ and $j=\deg s\le \kappa$, and apply \eqref{eq:core} with $B_u=B-e$, $N_u=N-e$, $g_u=g+2e$ and $h_u=h/u$. We obtain the condition $N_u\le5B_u$ from $9B\ge2N$ and $4e\le N/9$, while $(sQ,h_u)=1$ holds by the choice of the common divisor $u$. For Liouville the factor $\lambda(u)$ separates immediately, whereas for M\"obius we write
\[
 \mu(uH)=\mu(u)\mu(H)\one_{(u,H)=1},\qquad H=as^2Q+h_u.
\]
Splitting $a$ into its $q^e$ residue classes modulo $u$ turns the last condition into a weight on $Q$. The contribution of the class $u,s$ to the original average has prefactor $q^{-e-2j}$ when written as an average over the entire core layer with zero weights outside the class. Applying \eqref{eq:core} in each of the $q^e$ residue classes, we bound this contribution by $q^{-e-2j}\cdot q^e\cdot(N+1)^3q^{-L/2}$, up to a constant. There are at most $q^e$ choices of $u$ and $q^j$ choices of $s$, so the pairs with given $e,j$ contribute $\ll_q q^{e-j}(N+1)^3q^{-L/2}$ in total. Summing over $e,j\le\kappa$ gives
\[
 \ll_q (N+1)^3 q^{-L/2}\sum_{e,j\le \kappa}q^{e-j}\ll_q (N+1)^3 q^{\kappa-L/2}.
\]
We obtain \eqref{eq:II} after decreasing $c$. For the last assertion use $g\ge3\varepsilon n-1$.
\end{proof}

\section{Character sums and the averaged progression estimate}
\label{sec:typeI}

\subsection{Small moduli and a bound for reciprocal roots}
We include a proof of the one-point estimate, a special case of \cite[Theorem~1.2]{DuUniform}. We fix $\delta=13/1000<1/74$. For all sufficiently large $m$, uniformly over additive characters $\xi$ on the coefficient space $V_m$,
\begin{equation}\label{eq:walsh}
 \left|\sum_{v\in V_m} f(T^m+v)\xi(v)\right|
 \le q^{(1-\delta)m}.
\end{equation}

We give the one-row argument for $\mu$, since the position of the mark determines the exponent available in the progression estimate. We write $\mu_\xi(F)=\mu(F)\xi(F-T^m)$ for $F\in\M_m$ and take
\[
 \nu=\lfloor(m-16)/74\rfloor,\quad r=2\nu+((m+1)\bmod 2),\quad
 d=(m+r-1)/2,\quad t=16\nu,\quad J=8\nu.
\]
These choices are not optimised. They are dictated by the two inequalities for $l$ below, which need $m\ge74\nu+16$, and $\delta=13/1000$ is a convenient fixed number below $1/74$.
For $\pi\in\I_r$ let $Z_\pi$ count the primes of degree $t$ dividing $C=U_\pi(F)$. Since $C$ is uniform on $\M_d$ by Lemma~\ref{lem:axis}, each such prime divides $C$ with probability $q^{-t}$, so $\Av_F Z_\pi=p_t:=I_t q^{-t}$. Moreover $d\le38\nu+45<48\nu=3t$ once $\nu\ge5$, so $Z_\pi\le2$.

To compute the mixed moment with a second axis $\tau\ne\pi$ in $\I_r$, we average over the translates $F+\tau x^2$ with $x\in V_{m-d}$. They preserve $Z_\tau$ and change $C$ by $U_\pi(\tau)x$. Since $\pi\tau$ is squarefree, $U_\pi(\tau)\ne0$, and its degree is less than $r<t$. The average of $Z_\pi$ over these translates is $p_t$ for each $F$, since $m-d\ge t$. Thus $\Av_F(Z_\tau Z_\pi)=p_t^2$. Averaging the centered counts over $\pi$ and using Cauchy--Schwarz gives
\begin{equation}\label{eq:oneaxis}
 p_t|\Av_F \mu_\xi(F)|
 \le \max_{\pi\in\I_r}|\Av_F Z_\pi \mu_\xi(F)|+O(I_r^{-1/2}).
\end{equation}

We fix $\pi$. Fibres with $\pi\mid C$ or $\deg C_{\rm full}>2\nu$ have total measure $O_q(q^{-\nu})$ by uniformity and Lemma~\ref{lem:apfull} with slope $1$. On each remaining fibre we write $Z_\pi=\sum_{P\in\I_t}\one_{P\mid C}$. The indicators are constant on the fibre and at most two of them are nonzero, so it suffices to bound the average of $\mu_\xi$ over the fibre for each $P\in\I_t$ with $P\mid C$ and to multiply by $2$. We fix such a prime $P$. Then $P\parallel C$. We also fix $F_*$ in the fibre and write $\pi F_*=G_0^2+TC^2$. As $F$ varies over the fibre, the product $\pi F$ takes the form
\[
                 (G_0+\pi x)^2+TC^2,\qquad x\in V_{m-d}.
\]
Here $\mu(F)=-\mu(\pi F)$ since $\pi\nmid C$. We put $R_0=T^2C_{\rm full}^2$ and split $x$ into residue classes $x_0+R_0y$ with $y\in V_l$, $l=m-d-\deg R_0$. The inequalities $m\ge74\nu+16$ and $r\le2\nu+1$ give
\[
 l\ge (m-r+1)/2-2-4\nu\ge2t,\qquad
 l-(d-t)\ge t-(r-1)-2-4\nu\ge J .
\]
In the local formula \eqref{tb:local}, taken from~\cite[Theorem~3.1]{WDS2026}, the repeated factors are now fixed. We take $M$ to be the product of the simple primes of $C$ other than $P$. Three applications of \eqref{tb:cs} with directions in $MV_{l-\deg M}$ remove this one group of primes as in the proof of Lemma~\ref{lem:nine}. The character is constant times an additive character of $y$ and disappears after two differences. The three increments $\sqrt{\overline{\pi R_0 u_i}}$ at $P$ ($i=1,2,3$) are independent as random variables. The probability that they are linearly dependent over $\Ftwo$ is at most $7q^{-J}$, since $P\nmid\pi R_0M$ and $l-\deg M\ge J$.

For linearly independent increments write $\Gamma$ for their span. We do not apply Lemma~\ref{lem:cubicavg} itself, since here $l\ge2t$ lies outside its range $m_1\le2t$. We only reuse the variables $\eta,w$, the element $\varrho$ and the polynomial $\Phi$ from its proof, with $D=C$, $Z(y)=Z_0+\pi R_0y$ where $Z_0=G_0+\pi x_0$, and slope $\pi R_0$ in place of its coefficient $C$; thus the polynomial $C$ of this section plays the role of $D$ there. Since $l\ge2t$, the cubic variable $w$ is uniform on $k_P$: after writing $y=X+PY$, the reduction $V_{l-t}\to k_P$ has precisely $q^{l-2t}$ preimages at each point. The cubic coefficient $a_\eta$ is nonzero whenever $\eta\notin\Gamma$, as shown in the proof of Lemma~\ref{lem:cubicavg}, while if $\eta\in\Gamma$ a local factor vanishes. For a nonzero cubic coefficient $a$, the squared modulus of the complete mean is at most $4/|k_P|$, which is the cubic case of Weil's bound~\cite{Weil1948}, \cite[Theorem~5.38]{LidlNiederreiter1997}; here it follows directly, since differencing in $v$ leaves the condition $\sqrt{av}+av^2=0$, equivalently $v=0$ or $av^3=1$. Taking the eighth root, we bound the mean on each class by
\[
          (2q^{-t/2}+7q^{-J})^{1/8}\ll q^{-\nu}.
\]
Since $Z_\pi$ is constant on each fibre and is a sum of at most two such indicators, \eqref{eq:oneaxis} and $I_j\ge q^j/(2j)$ give $|\Av_F \mu_\xi(F)|\ll_q m^{3/2}q^{-\nu}$. We have proved \eqref{eq:walsh} for $\mu$ with any fixed exponent less than $1/74$.

For $\lambda$ one may deduce this from the corresponding $\mu$ bound with $\delta<\delta_1<1/74$. Inserting $\lambda(F)=\sum_{e^2\mid F}\mu(F/e^2)$ and writing $F=e^2F_0$ pulls the character back under $F_0\mapsto e^2F_0$, with a constant phase. Extending the estimate to small degrees by a constant, we obtain the upper bound
\[
 \ll_{q,\delta_1} \sum_{j\le m/2} q^j q^{(1-\delta_1)(m-2j)}
 \ll_{q,\delta_1} q^{(1-\delta_1)m}.
\]
For any monic modulus $M$, the map $v\mapsto v\bmod M$ on $V_m$ is additive. Let $\mathcal K$ be its kernel. If the condition $T^m+v\equiv a\bmod M$ has a solution $v_0$, its indicator is
\[
 \one_{v-v_0\in \mathcal K}=\frac1{|\mathcal K^\perp|}
           \sum_{\xi\in \mathcal K^\perp}\overline{\xi(v_0)}\xi(v),
 \qquad \mathcal K^\perp=\{\xi\in\widehat V_m:\xi|_{\mathcal K}=1\}.
\]
Thus the sum of the absolute values of the coefficients is one. From \eqref{eq:walsh} and the empty-class case we conclude that

\begin{equation}\label{eq:small}
 \left|\sum_{\substack{F\in\M_m\\F\equiv a\bmod M}} f(F)\right|
 \le q^{(1-\delta)m}.
\end{equation}

\begin{lemma}\label{lem:weak}
Let $M$ be monic of degree $l<m$ and $(a,M)=1$. Writing $\vphi(M)=\#(\Fq[T]/M)^\times$, we have
\begin{equation}\label{eq:weak}
 \#\{P\in\I_m:P\equiv a\bmod M\}
 =\frac{I_m}{\vphi(M)}+O_q\left(\frac{l+1}{m}q^{(1-\delta)m}\right).
\end{equation}
\end{lemma}
\begin{proof}
For a nonprincipal Dirichlet character $\chi$ modulo $M$, extended by zero on nonunits, the series
\[
 L_\chi(u)=\sum_{j\ge0}u^j\sum_{F\in\M_j}\chi(F)
\]
is a polynomial of degree less than $l$, since each residue class contains $q^{j-l}$ elements of $\M_j$ for $j\ge l$ (see \cite[Chapter~4]{Rosen2002}). Unique factorization gives formal power series identities
\[
 L_\chi(u)=\prod_P(1-\chi(P)u^{\deg P})^{-1},\qquad
 L_\chi(u)^{-1}=\sum_{j\ge0} c_j u^j,\qquad
 c_j=\sum_{F\in\M_j}\mu(F)\chi(F).
\]
For the moment we fix $M$. Summing \eqref{eq:small} over its residue classes, we see that $|c_j|\le q^l q^{(1-\delta)j}$ for all sufficiently large $j$. Let $1-\rho u$ divide $L_\chi$ and write $\Psi=L_\chi/(1-\rho u)=\sum_i b_i u^i$. By comparing coefficients in $\Psi/L_\chi$ we obtain, as soon as $j-\deg \Psi$ exceeds the preceding threshold,
\[
 |\rho|^j=\left|\sum_{i=0}^{\deg \Psi}b_i c_{j-i}\right|
 \le q^l\left(\sum_i|b_i|\right) q^{(1-\delta)j}.
\]
Taking $j$th roots and letting $j$ tend to infinity, we obtain $|\rho|\le q^{1-\delta}$ independently of $M$. The Riemann hypothesis for curves would give $|\rho|\le q^{1/2}$; the weaker bound suffices here, and it is derived from \eqref{eq:small} alone. We compare the Euler product with $L_\chi=\prod_\nu(1-\rho_\nu u)$ in the logarithmic derivative $uL_\chi'/L_\chi$ and obtain
\[
 \sum_{F\in\M_m}\Lambda(F)\chi(F)=-\sum_\nu\rho_\nu^m,\qquad
 |\rho_\nu|\le q^{1-\delta},
\]
where $\Lambda(P^a)=\deg P$ for $a\ge1$ and $\Lambda$ vanishes elsewhere. Since the number of reciprocal roots counted with multiplicity is at most $l$, we may remove the proper prime powers and obtain
\[
 m\left|\sum_{P\in\I_m}\chi(P)\right|
 \le lq^{(1-\delta)m}+\sum_{d\mid m,\ d<m}dI_d
 \ll_q (l+1)q^{(1-\delta)m}.
\]
All degree-$m$ primes are units modulo $M$. The principal character therefore contributes exactly $I_m/\vphi(M)$ after inversion, and the remaining characters enter with coefficients of modulus $1/\vphi(M)$. We have proved \eqref{eq:weak}, also when the unit group is trivial.

\end{proof}

For degrees $l=o(m)$ we shall freely sum \eqref{eq:weak} over all moduli up to degree $l$, one reduced class per modulus. The total error is $q^{(1-\delta+o(1))m}$, and this short argument suffices for the rough layers. To reach degrees close to $m/2$ in Theorem~\ref{th:I} we have to average before estimating the character sums.

\subsection{A large sieve on monic layers}
For $D\ge1$ and $P\in\I_D$ let $\chi$ run over the nonprincipal characters modulo $P$, with a star on the sum. For any complex coefficients $u_F$,
\begin{equation}\label{eq:LS}
 \sum_{P\in\I_D}\frac1{\vphi(P)}\sum_\chi^*
 \left|\sum_{F\in\M_a}u_F\chi(F)\right|^2
 \le q^{\max(a,2D)-D}\sum_{F\in\M_a}|u_F|^2 .
\end{equation}
This is a form of the multiplicative large sieve inequality (see Montgomery~\cite{Montgomery1971} for the integers and Hsu~\cite[Theorem~3.2]{Hsu1996} for $\Fq[T]$); on monic layers and prime moduli of one degree it has the following short proof. We embed $\M_a$ in a translate of $V_{\max(a,2D)}$. In counting measure on that translate the character vectors are mutually orthogonal by complete residue sums modulo one prime or the product of two distinct primes. Their squared norms are $q^{\max(a,2D)-D}\vphi(P)$, so we may extend the coefficients by zero and apply Bessel's inequality. The same inequality holds with $\chi^2$ in place of $\chi$, since the character group at $P$ has odd order $q^D-1$.

For later use let $\mathrm d(F)$ be the number of monic divisors of $F$. Since pairs of divisors $u,v$ of $F$ are encoded by the ordered factorization
\[
 F=(u,v)\cdot\frac u{(u,v)}\cdot\frac v{(u,v)}\cdot\frac F{[u,v]},
\]
where $[u,v]$ is the monic least common multiple, we have
\[
 \sum_{F\in\M_b}\mathrm d(F)^2\le \binom{b+3}{3} q^b\le(b+1)^3q^b .
\]

\subsection{A Vaughan identity with a square term}
The following lemma combines a polynomial analogue of Vaughan's identity~\cite{Vaughan1977} with \eqref{eq:LS}. The square term accounts for the factor $L_{\eta^2}(u^2)$ in the generating function of $\lambda$.
\begin{lemma}\label{lem:vaughan}
Let $\psi$ be any character modulo a monic $M$ of degree $l<D$, and $2(D+l)\le m$. Then
\begin{equation}\label{eq:vaughan}
 \sum_{P\in\I_D}\frac1{\vphi(P)}\sum_\chi^*
 \left|\sum_{F\in\M_m} f(F)\psi(F)\chi(F)\right|
 \le 3(m+1)^3 q^{E(m,D)},
\end{equation}
where $E(m,D)=\max(m/2+D,7m/8,m-D)$.
\end{lemma}
\begin{proof}
For $\eta=\psi\chi$ write $L=L_\eta$, $M_0=1/L$ and $A=\sum_F f(F)\eta(F)u^{\deg F}$, summing over all monics. Then $A=M_0 S$, where $S=1$ for $\mu$ and $S=L_{\eta^2}(u^2)$ for $\lambda$. If brackets denote truncation through $k=\lfloor m/4\rfloor$, we obtain by direct multiplication
\begin{equation}\label{eq:identity}
 A=[A]+[M_0]S-L[M_0][A]+(M_0-[M_0])(S-L[A]).
\end{equation}
The hypothesis $l<D$ implies $(P,M)=1$. By the Chinese remainder theorem, $\eta$ is nonprincipal modulo $MP$ even if $\psi$ is principal. Consequently $\deg L<D+l$, and
\[
 \deg\big(L[M_0][A]\big)< D+l+2k\le m .
\]
The first and third terms of \eqref{eq:identity} therefore vanish in degree $m$. In the last term both factors start in degree $k+1$ or later, since $S=LA$. Its coefficient at $m$ is
\[
 \sum_{\substack{a+b=m\\a,b>k}}
 \bigg(\sum_{U\in\M_a}\mu(U)\eta(U)\bigg)
 \bigg(\sum_{V\in\M_b}v(V)\eta(V)\bigg).
\]
Indeed a monic square has a unique monic square root, and multiplication by $L$ inserts an arbitrary monic cofactor. Hence the weight $v$ that occurs here is

\[
 v(V)=\one_{f=\lambda}\one_{V\ {\rm square}}
 -\sum_{\substack{e\mid V\\\deg e\le k}} f(e),\qquad |v(V)|\le2\mathrm d(V).
\]
The weight $v$ is independent of $P,\chi$, and we absorb the fixed $\psi$ into the weights. The sum of squared absolute values of the first weight is at most $q^a$, and for the second it is at most $4(b+1)^3q^b$ by the divisor bound. For each split, Cauchy--Schwarz in $(P,\chi)$ with measure $1/\vphi(P)$ and two applications of \eqref{eq:LS} give the upper bound
\[
 \big(q^{\max(a,2D)-D}q^a\big)^{1/2}
 \big(4(b+1)^3q^{\max(b,2D)-D}q^b\big)^{1/2}
 \le 2(m+1)^2q^{e(a,b)},
\]
where
\[
 e(a,b)=\tfrac12\big(a+b+\max(a,2D)+\max(b,2D)\big)-D .
\]

If both lengths exceed $2D$, the exponent is $m-D$. If neither does, it is $m/2+D$, and in the mixed case it is $m-\min(a,b)/2\le7m/8$.

The second term in \eqref{eq:identity} survives only for $\lambda$, with $a+2b=m$ and $a\le k$. It is a sum of products of the degree-$a$ M\"obius sum against $\eta$ and the degree-$b$ sum against $\eta^2$. Applying \eqref{eq:LS} to $\chi$ and $\chi^2$ bounds each by $q^{e(a,b)}$, where $a\le b$ and $a+b\le5m/8$. For $2D\le a$, $a\le2D\le b$ and $b\le2D$, respectively, the exponent is $a+b-D$, $m/2$ and $(a+b)/2+D$, each at most $E(m,D)$. Summing over at most $m+1$ splits of each kind, we prove \eqref{eq:vaughan}.
\end{proof}

\subsection{Reduction of nonunit classes}
We record the form with a fixed cofactor, since later an extra divisor will be imposed on $G$. Suppose $D>l$, $M$ is monic of degree $l$, $a$ is a polynomial coprime to every $P\in\I_D$, and $u=(M,a)$. We put $e=\deg u$ and $m=n-e$. If $2(D+l)\le m$, then for large $m$
\begin{align}
 \sum_{P\in\I_D}\left|\sum_{\substack{G\in\M_n\\G\equiv a\bmod PM}}f(G)\right|
 &\le 3(m+1)^3 q^{E(m,D)}\notag\\
 &\quad +\frac2D\left(q^{l+(1-\delta)m}+q^{m-D}\right).
 \label{eq:fixed}
\end{align}
To see this write $M=uM_1$, $a=ua_1$ and $G=uF$. Then $(M_1,a_1)=1$ even when $u$ and $M_1$ share prime factors, since at every prime the power divided out is the smaller of its two exponents in $M$ and $a$. We have
\[
 G\equiv a\bmod PM\ \Longleftrightarrow\
 F\equiv a_1\bmod M_1,\quad F\equiv a_1\bmod P.
\]
For $\psi\bmod M_1$ let $\widetilde\psi(F)=\psi(F)\one_{(F,u)=1}$ in the M\"obius case and $\widetilde\psi=\psi$ in the Liouville case. The former is precisely the lift to modulus $M$ extended by zero on nonunits. Character inversion gives
\begin{equation}\label{eq:crt-row}
\begin{aligned}
 &\sum_{\substack{G\in\M_n\\G\equiv a\bmod PM}}f(G)\\
 &\qquad=\frac{f(u)}{\vphi(M_1)}\sum_{\psi\bmod M_1}\overline{\psi(a_1)}
 \frac1{\vphi(P)}\sum_{\chi\bmod P}\overline{\chi(a_1)}
 \sum_{F\in\M_m} f(F)\widetilde\psi(F)\chi(F).
\end{aligned}
\end{equation}
We fix $\psi$ before summing the absolute values over $P$. Since the fixed character has modulus of degree at most $l$, Lemma~\ref{lem:vaughan} bounds the contribution from nonprincipal $\chi$ by the first term of \eqref{eq:fixed}. The normalization $1/\vphi(M_1)$ cancels the number of choices of $\psi$.

For the principal $\chi$, removing the condition $P\nmid F$ costs at most $q^{m-D}$ per prime. The weight left over is constant on each of the $q^l$ classes modulo $M$, so \eqref{eq:small} bounds the resulting sum by $q^{l+(1-\delta)m}$. Multiplying by $I_D/(q^D-1)\le2/D$ proves \eqref{eq:fixed}. This argument also permits a different reduced target $a_P$ modulo each $P$, with the class modulo $M$ unchanged; the only alteration in \eqref{eq:crt-row} is that $\overline{\chi(a_1)}$ becomes $\overline{\chi(a_P u^{-1})}$, which still has modulus one.

\begin{proof}[Proof of Theorem~\ref{th:I}]
If $D\le l+\Delta$, applying \eqref{eq:small} separately to each progression gives a total of at most $q^{2l+\Delta+(1-\delta)n}$. This is at most $q^{n-\Delta}$ exactly when $2l+2\Delta\le\delta n$, which holds for large $n$ since $200l\le n$ and $\Delta=O(\log n)$. In the remaining range $D>l+\Delta$ we eventually have $D>\deg h$, so \eqref{eq:fixed} applies with $M=d$ and $a=h$, since $e\le\deg h$ and $2(D+l)\le m$. Each term in the maximum defining $E(m,D)$ is at most $n-l-\Delta$, where we use $2l+\Delta\le\delta n$. Hence, when we sum over at most $q^l$ cofactors, we lose at most $[3(n+1)^3+4]q^{n-\Delta}\le28n^3 q^{n-\Delta}$.
\end{proof}

\section{Separating primes from products of two and three primes}
\label{sec:sieve}

For a monic $F$ let $\rho_b(F)$ indicate that $F$ has no prime divisor of degree less than $b$, and write
\[
 \Sigma_{b,y}(F)=\sum_{b\le D\le y}\sum_{P\in\I_D}\one_{P\mid F},
 \qquad W(F)=1-\Sigma_{b,y}(F).
\]
Assume $n/4<b\le n/3$, $b\le y<n/2$ and $y/n\to1/2$. Then $|W|\le2$ on $\M_n$. We will use the following elementary estimate also for nonnegative weights $\mathcal U$ that may exceed one.

\begin{lemma}\label{lem:strip}
Suppose that $\mathcal U\ge0$ on $\M_n$ and that, for $m\ge b$ and every product $A$ of one or two primes of degrees at least $b$ with $\deg A=n-m$,
\[
 \sum_{P\in\I_m}\mathcal U(AP)\le C I_m V .
\]
Then
\begin{equation}\label{eq:strip}
 \sum_{F\in\M_n} \mathcal U(F)\left|\one_{F\in\I_n}-W(F)\rho_b(F)\right|
 \ll C I_n V\left(\frac{\lfloor n/2\rfloor-y}{n}
        +\frac{(n-3b+1)^2}{n^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
On the support of $\rho_b$ there are at most three prime factors, counted with multiplicity. A product of two has weight zero if the smaller degree lies in $[b,y]$, since the larger degree exceeds $y$. It remains to count pairs whose smaller degree is in $(y,\lfloor n/2\rfloor]$, and for each split $i+j=n$ the hypothesis gives the upper bound $CVI_i I_j\ll CV q^n/n^2$. For three factors each ordered degree triple contributes $\ll CV q^n/n^3$ by the same argument. Subtracting $b$ from each degree, we find $\binom{n-3b+2}{2}$ possible triples; the bounds include repeated factors, and \eqref{eq:pi} gives \eqref{eq:strip}.
\end{proof}

\subsection{Equal least degrees}
For $\sigma<b$ we must remove the factors in $[\sigma,b)$ without introducing a dependence between the first selected prime and the remaining factor. We use a weighted form of Buchstab's identity (see \cite[Section~11.1]{FriedlanderIwaniec2010}) in which the weight is shared among primes of the least degree. Let $\Omega_j(A)$ count degree-$j$ prime factors with multiplicity, and put
\[
 \varpi_j(A)=\frac{\rho_j(A)}{1+\Omega_j(A)} .
\]
For each $F\in\M_n$ we have
\begin{equation}\label{eq:frac}
 \rho_b(F)=\rho_\sigma(F)-
 \sum_{\sigma\le j<b}\sum_{\substack{P\in\I_j\\P\mid F}} \varpi_j(F/P)+e_\sigma(F),
 \qquad |e_\sigma(F)|\le\sum_{\deg P\ge \sigma}\one_{P^2\mid F}.
\end{equation}
Indeed only the least degree can contribute. If it lies in the indicated interval the sum equals the number of distinct primes of that degree divided by the number with multiplicity. Thus distinct primes of equal degree cause no loss, and $W(PA)=W(A)$ for $P\in\I_j$, $j<b$. The sum of the error bound in \eqref{eq:frac} over $\M_n$ is $O(q^{n-\sigma})$, by counting multiples of squares.

\subsection{Proof of the shifted-prime estimate}
\begin{proof}[Proof of Theorem~\ref{th:prime}]
For sufficiently large $n$ choose
\begin{align*}
 b&=\left\lfloor(n-\lfloor\sqrt n\rfloor)/3\right\rfloor,\qquad
 \sigma=\lfloor20\log_q n\rfloor,\qquad k=\left\lceil\frac{7\log n}{\log\log n}\right\rceil,\\
 L&=k\sigma,\qquad y=\lfloor n/2\rfloor-L-\Delta-\deg h.
\end{align*}
Here $L\ll_q(\log n)^2/\log\log n$. The constants $20$ and $7$ are not optimised; they give $q^{-\sigma/2}\ll_q n^{-10}$ and a truncation error $O(n^{-5})$ below. By Lemma~\ref{lem:strip} with $\mathcal U=V=C=1$ the cost of replacing the prime indicator by $W\rho_b$, divided by $I_n$, is $O_{q,h}((L+\Delta+1)/n)$. The contribution of three factors alone is $O(1/n)$. A fixed positive proportion between $b$ and $n/3$ would leave a bounded error in this last estimate, which explains the need for a shrinking relative gap.

We apply \eqref{eq:frac} to the sum with weight $W(F)f(F+h)$. For each $j$ the subtracted sum is
\[
 \sum_{A\in\M_{n-j}}\sum_{P\in\I_j}W(A)\varpi_j(A) f(AP+h).
\]
Applying Theorem~\ref{th:II} with the prime indicator on the short side and $W(A)\varpi_j(A)/2$ on the long side bounds the total of these sums in absolute value by
\[
 \ll n q^n\left(q^{-\sigma/2}+q^{-c\lfloor\sqrt n\rfloor}\right)\ll_q q^n n^{-9}.
\]
The error term in \eqref{eq:frac} costs $O(q^{n-\sigma})$. We still have to estimate the sum with $\rho_\sigma$.

We approximate $\rho_\sigma$ by its truncation $\rho_\sigma^{(k)}$ defined below. Let $\omega_{<\sigma}(F)$ be the number of distinct prime factors of $F$ of degree less than $\sigma$. With $d$ restricted to squarefree products of these primes, put
\[
 \rho_\sigma^{(k)}(F)=\sum_{\substack{d\mid F\\\omega(d)\le k}} \mu(d)
       =\sum_{j=0}^k(-1)^j\binom{\omega_{<\sigma}(F)}j ,
\]
where $\omega(d)$ counts distinct prime divisors. This is the truncation of Brun's pure sieve (see \cite[Chapter~6]{FriedlanderIwaniec2010}). The difference $|\rho_\sigma^{(k)}(F)-\rho_\sigma(F)|$ vanishes for $\omega_{<\sigma}(F)\le k$ and equals $\binom{\omega_{<\sigma}(F)-1}{k}\le\binom{\omega_{<\sigma}(F)}k$ otherwise. We count the $k$-element sets of prime divisors of degree less than $\sigma$ by their products. Each such product $d$ has degree at most $k\sigma=L<n$ and divides exactly $q^{n-\deg d}$ monic polynomials of degree $n$. Thus, upon allowing repetitions in the ordered sum,
\[
 \Av_{F\in\M_n}|\rho_\sigma^{(k)}(F)-\rho_\sigma(F)|\le
 \frac{1}{k!}\left(\sum_{1\le i<\sigma}I_i q^{-i}\right)^k
 \le\left(\frac{e(1+\log \sigma)}{k}\right)^k\le n^{-5}.
\]
Indeed $\log k=\log\log n-\log\log\log n+O(1)$ and $\log(1+\log \sigma)=O_q(\log\log\log n)$, so the logarithm of the penultimate bound is $(-7+o(1))\log n$. Since $|W|\le2$, the cost before division by $I_n$ is at most $2q^n n^{-5}$. Every divisor retained is coprime to every marked prime.

The constant term of $W$ now costs $\ll q^{L+(1-\delta)n}$ by \eqref{eq:small}, after setting $G=F+h$. The other term is a sum of \eqref{eq:I} over $b\le D\le y$ and $0\le l\le L$, with $w(d)=\mu(d)$ on the allowed divisors. Our choice of $y$ ensures the degree condition for every pair, and their total is $\ll n^5 q^{n-\Delta}\ll q^n n^{-7}$. Dividing by $I_n$ and adding the error from \eqref{eq:strip} proves \eqref{eq:prime}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:signs}]
For the squarefree density, which is the linear case of Lando's theorem~\cite[Theorem~1]{Lando2015}, we give a direct argument to exhibit the local factors. For fixed $k$ we exclude $Q^2\mid P+h$ for all $Q\nmid h$ of degree at most $k$. By \eqref{eq:weak} and the Chinese remainder theorem the resulting proportion tends to the corresponding finite product defining $c_q(h)$. For $k<\deg Q\le\delta n/4$, sum \eqref{eq:weak} for the class $-h$ modulo $Q^2$. After division by $I_n$ the main terms are $O_q(q^{-k})$ and the errors tend to zero. For $\delta n/4<\deg Q\le n/2$ we count all monic multiples of $Q^2$ and obtain $O_q(n q^{-\delta n/4})$ after normalization. For $n>\deg h$ no larger square can divide $P+h$, and we obtain the assertion on letting $k\to\infty$, since the product converges to a positive number. Now use
\[
 2\one_{\mu=\epsilon}=\mu^2+\epsilon\mu,\qquad
 2\one_{\lambda=\epsilon}=1+\epsilon\lambda
\]
on nonzero arguments and apply Theorem~\ref{th:prime}. In the conditional M\"obius proportion only the signed term needs a rate, since the squarefree proportion is bounded away from zero.
\end{proof}

\section{A moving roughness condition}
\label{sec:rough}
We now prove Theorem~\ref{th:rough}; the density $V_h(z)$ can be almost as small as $1/n$. In particular the absolute errors used for products of two and three primes in the preceding proof no longer suffice. We shall retain the factor $V_h(z)$ both there and when estimating the cost of truncating the sieve on the input.

\subsection{Bonferroni inequalities by degree ranges}
Let $\mathcal P$ be any set of primes of degree at most $v$, and let $X_Q$ be zero-one variables for $Q\in\mathcal P$. We partition the set into bins
\[
 \mathcal P_i=\{Q\in\mathcal P:2^{-i-1}v<\deg Q\le2^{-i}v\},\qquad i\ge0.
\]
We use only nonempty bins. Given an integer $k\ge1$, put $m_i=2(k+i)+2$, $K_i=\sum_{Q\in\mathcal P_i} X_Q$ and
\[
 \mathcal U_i=\sum_{j=0}^{m_i}(-1)^j\binom{K_i}j,\qquad
 \mathcal D_i=\binom{K_i}{m_i},\qquad
 \mathcal U=\prod_i \mathcal U_i,\qquad \mathcal D_*=\sum_i \mathcal D_i\prod_{j\ne i}\mathcal U_j .
\]
These are Bonferroni inequalities truncated separately in each bin, in the spirit of Brun's pure sieve~\cite[Chapter~6]{FriedlanderIwaniec2010}. By binomial inversion followed by telescoping we obtain
\begin{equation}\label{eq:bracket}
 0\le \mathcal U-\prod_{Q\in\mathcal P}(1-X_Q)\le \mathcal D_* .
\end{equation}
For $0\le m<N$, the identity $\sum_{j\le m}(-1)^j\binom Nj=(-1)^m\binom{N-1}m$ follows from Pascal's formula. The full sum is zero for $N>0$. Applying these identities at $m_i$ and $m_i-1$, we obtain
\[
 \mathcal U_i-\mathcal D_i\le \one_{K_i=0}\le \mathcal U_i .
\]
To compare products, we subtract one factor at a time and bound each unchanged avoidance indicator by $\mathcal U_j\ge0$. In this way we obtain \eqref{eq:bracket} without multiplying possibly negative lower bounds. In the multilinear expansion of $\mathcal U$ a subset of primes has coefficient $0$ or $\pm1$. For $\mathcal D_*$ the same holds in each summand indexed by $i$ separately. A subset reaching the cutoffs in several bins can occur in several summands, so we allow a factor $1+\lfloor\log_2 v\rfloor$ in bounding absolute coefficients of $\mathcal D_*$. In either expansion the sum of prime degrees in a monomial is at most
\begin{equation}\label{eq:degree}
 \sum_{i\ge0}(2k+2i+2)2^{-i}v\le4(k+2)v .
\end{equation}

We suppose for the moment that the variables are independent with probabilities $p_Q\le1/2$ and $\sum_{\mathcal P_i}p_Q\le4$. We write $V=\prod_Q(1-p_Q)$. Then
\begin{equation}\label{eq:model}
 V\le \E \mathcal U\le V(1+O(4^{-k})),\qquad \E \mathcal D_*\ll V4^{-k}.
\end{equation}
In fact we put $V_i=\prod_{Q\in\mathcal P_i}(1-p_Q)$, so $V_i\ge e^{-8}$ by $\log(1-p)\ge-2p$ on $[0,1/2]$. The expectation of a binomial coefficient counts subsets of the indicated size with their inclusion probabilities. Hence
\[
 \E \mathcal D_i=\sum_{\substack{S\subseteq\mathcal P_i\\|S|=m_i}}
       \prod_{Q\in S} p_Q
 \le \frac{4^{m_i}}{m_i!}\ll 2^{-m_i}.
\]
With $\eta_i=\E \mathcal D_i/V_i$, we have $\sum_i\eta_i\ll4^{-k}$ because $m_i=2(k+i)+2$. By independence across bins,
\[
 \frac{\E \mathcal U}{V}\le\prod_i(1+\eta_i),\qquad
 \frac{\E \mathcal D_*}{V}\le \sum_i\eta_i\prod_{j\ne i}(1+\eta_j).
\]
Using $1+x\le e^x$, we prove \eqref{eq:model}. All probabilities used below are at most $1/2$ and $2/|Q|$. We obtain the bin hypothesis from \eqref{eq:pi}, since the harmonic sum over a dyadic interval of positive integers is at most $2$.

\subsection{Prime counts with a multiplier}
We take $\mathcal P=\mathcal Q_z$, $v=z$ and $X_Q=\one_{Q\mid F+h}$, writing $\mathcal U_z(F)$ and $\mathcal D_z(F)$ for the resulting weights $\mathcal U,\mathcal D_*$. We set $R=4(k+2)z$ and take $k\to\infty$ sufficiently slowly that $R=o(n)$. For $m\ge n/4$, $m\le n$, and $A$ coprime to every $Q\in\mathcal Q_z$, consider $F=AP$, $P\in\I_m$. Every monomial indexed by a squarefree product $c$ imposes a single reduced class $P\equiv-hA^{-1}\bmod c$. Thus the difference between the prime average of either weight and its model average with $p_Q=1/(|Q|-1)$ is at most
\[
 \ll_q (R+1)^2q^{R-\delta m}
\]
by Lemma~\ref{lem:weak}. Indeed there are at most $2q^R$ available moduli and each coefficient has modulus at most $1+\lfloor\log_2 z\rfloor\le R+1$. The model probability for $c$ is exactly $1/\vphi(c)$ by multiplicativity. On the other hand,
\[
 \log V_h(z)=-\sum_{j\le z,\ j\ge1} I_j q^{-j}+O_{q,h}(1)
             =-\log z+O_{q,h}(1)
\]
by \eqref{eq:pi} and convergence of $\sum_Q |Q|^{-2}$. Hence, uniformly for these $A,m$,
\begin{equation}\label{eq:mult}
 \Av_{P\in\I_m}\mathcal U_z(AP)\sim V_h(z),\qquad
 \Av_{P\in\I_m} \mathcal D_z(AP)=o(V_h(z)).
\end{equation}
Taking $A=1$ and $m=n$ in \eqref{eq:mult} and using \eqref{eq:bracket}, we prove the count in \eqref{eq:rough}, and we may replace the roughness condition in the signed prime sum by $\mathcal U_z$ at cost $o(I_nV_h(z))$.

Over $\Ftwo$, if $h(x)=1$, all primes of degree $n>1$ satisfy $P(x)=1$. Of the two units modulo $(T-x)^2$, precisely one makes $P+h$ divisible by $T-x$ exactly once. This modulus is coprime to every $c$ above, so imposing that unit class multiplies every model term by $1/2$, with the same negligible error by Lemma~\ref{lem:weak}. For the two places together the multiplier is $1/4$, which proves the last assertions of Theorem~\ref{th:rough}.

\subsection{The joint cost of the two truncations}
We use a second copy of \eqref{eq:bracket}, this time with all primes of degree at most $u\ge z$, the events $Q\mid F$, and the same depth $k$. We write $\mathcal U_u^{\rm in},\mathcal D_u^{\rm in}$ for the weights and $S=4(k+2)u$. If $S+R\le m$ and $F=AB$ with $B$ uniform on $\M_m$ and $A$ free of prime factors of degree at most $u$, then
\begin{equation}\label{eq:joint}
 \Av_{B\in\M_m}\mathcal D_u^{\rm in}(AB) \mathcal U_z(AB)\ll_{q,h} \frac{V_h(z)}{u}4^{-k}.
\end{equation}

To prove this, expand the product. By \eqref{eq:degree} every term has exactly its probability in a model of independent uniform residues modulo the individual primes. This remains true when a prime appears on both sides, since its two divisibility events are disjoint. In the model first reveal all input indicators $X_Q=\one_{Q\mid F}$, with probabilities $p_Q=1/|Q|$. Conditionally, the output indicators are independent, with probabilities $p^{\rm out}_Q(1-X_Q)$ for $p^{\rm out}_Q=1/(|Q|-1)$ on $\mathcal Q_z$. By \eqref{eq:model} the conditional mean of $\mathcal U_z$ is bounded by
\[
 (1+O(4^{-k}))\,V_h(z)\prod_{Q\in\mathcal Q_z}(1-p^{\rm out}_Q)^{-X_Q}.
\]
The extra product changes each input probability on $\mathcal Q_z$ to
\[
 \tilde p_Q=\frac{p_Q}{(1-p_Q)(1-p^{\rm out}_Q)+p_Q}=\frac1{|Q|-1}.
\]
The normalizing factor is $\prod_{Q\in\mathcal Q_z}(1+p_Qp^{\rm out}_Q/(1-p^{\rm out}_Q))\ll1$. The new probabilities still satisfy \eqref{eq:model}, and their avoidance product is at most $\prod_{\deg Q\le u}(1-|Q|^{-1})\ll_q1/u$. We apply \eqref{eq:model} to $\mathcal D_u^{\rm in}$ under this new distribution and obtain \eqref{eq:joint}. Estimating the input error without the output condition would lose a factor of order $z$.

\subsection{Completion of the signed estimate}
We choose $k\to\infty$ slowly enough that $k^4(z+1)\le n$ and $k^3\le\sqrt n$. Such a choice exists because $z=o(n)$. We take \begin{equation}\label{eq:slow}
 u=\lfloor n/k^2\rfloor,\quad b=\lfloor(n-u)/3\rfloor,\quad
 L=S+R,\quad y=\lfloor n/2\rfloor-3L-\Delta-\deg h .
\end{equation}
Thus $R=O(n/k^3)=o(u)$, $L=O(n/k)=o(n)$, $u\ge\sqrt n$ eventually, and $n-3b\ge u$. By \eqref{eq:mult}, with $\mathcal U=\mathcal U_z$ the two errors in \eqref{eq:strip} are $o(I_nV_h(z))$. It is enough to estimate
\[
 \sum_{F\in\M_n} W(F)\rho_b(F) \mathcal U_z(F)f(F+h).
\]
Apply \eqref{eq:frac} with $\sigma=u+1$. Since $\mathcal U_z$ is a sum of at most $2q^R$ monomials with coefficients bounded by one, the error from $e_\sigma$ is $O(q^{n+R-u})$. For a short prime $P\in\I_j$ with $u<j<b$, each monomial $c\mid AP+h$ can be separated as
\[
 \one_{c\mid AP+h}=\frac1{\vphi(c)}
       \sum_{\chi\bmod c}\overline{\chi(-h)}\,\chi(A)\chi(P),
\]
since $(c,h)=1$. As $|W(A)\varpi_j(A)|\le2$, the short-variable sums are together
\[
 \ll n q^{n+R}\big(q^{-u/2}+q^{-c_2 u}\big)=o(I_n V_h(z))
\]
by Theorem~\ref{th:II}, with $c_2>0$ depending only on $q$.

In the remaining sum replace $\rho_{u+1}$ by $\mathcal U_u^{\rm in}$. We apply \eqref{eq:joint} first with $A=1$ and then separately with $A$ equal to each marked prime of degree in $[b,y]$. In the latter case $m=n-\deg A\ge n-y>L$, and since $\sum_{b\le j\le y} I_j q^{-j}=O(1)$, the total cost is
\[
 \ll q^n V_h(z)4^{-k}/u=o(I_n V_h(z)),
\]
as $n/u\ll k^2$.

Expanding both upper weights leaves at most $4q^L$ pairs of divisors $d,c$ with $d\mid F$ and $c\mid F+h$. If $(d,c)\ne1$ there is no contribution, since $(c,h)=1$. With $G=F+h$ each remaining pair fixes a class $a$ modulo $M=dc$, given by $a\equiv h\bmod d$, $a\equiv0\bmod c$. For the unmarked part it suffices to use \eqref{eq:small}, while for a marked prime $P\in\I_D$ with $b\le D\le y$ we have the additional condition $a\equiv h\bmod P$. Although this last class varies with $P$, the argument for \eqref{eq:fixed} is unchanged. Indeed $g_0=(M,a)=c(d,h)$ is fixed, and the reduced class at $P$ is $hg_0^{-1}\bmod P$. Since $D>\max(\deg g_0,\deg h)$, this inverse exists and every character value at the reduced class has modulus one.

For $m=n-\deg g_0$ we have $\deg M\le L$, $\deg g_0\le L$ and $2(D+L)\le m$. Our choice of the upper endpoint in \eqref{eq:slow} ensures that $E(m,D)\le n-L-\Delta$ for large $n$, and the same bound holds for the other two exponents in \eqref{eq:fixed}. Summation over the divisor pairs and over $D$ therefore costs
\[
 \ll q^{L+(1-\delta)n}+n^4q^{n-\Delta}=o(I_nV_h(z)).
\]
This completes the proof of Theorem~\ref{th:rough}.

\section{Formal verification}
\label{sec:formal}
The Lean~4 development is the tag \texttt{v0.8.1-extensions} of~\cite{Du2026} (commit \texttt{21f9b7e}). It contains the module series Part~44 to Part~52 and the extension modules \mbox{\texttt{ExtensionSigns}} and \mbox{\texttt{ExtensionWeakRoots}}, all in the namespace \path{SuperPolyChar2}, which we suppress below. The table identifies corresponding mathematical statements. The correspondence is between statements and does not identify the two proofs.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.20\linewidth}>{\raggedright\arraybackslash}p{.76\linewidth}@{}}
\toprule
Result & Declaration \\
\midrule
\eqref{tb:bound} & \path{Part45p.three_bin_mobius_fibre}\\
Lemmas~\ref{lem:cuts} and~\ref{lem:lambdatail} for $\lambda$ & \path{Part45r.marked_primitive_liouville_head}\\
\eqref{eq:quarter} & \path{Part44x.field_mobius_quarter}\newline \path{Part44x.field_liouville_quarter}\\
\eqref{eq:marked} & \path{Part45v.marked_mobius_uniform}\newline \path{Part45r.marked_liouville_uniform}\\
\eqref{eq:walsh} & \path{Part44a.one_point_walsh}\newline \path{Part44a.one_point_liouville_walsh}\\
\eqref{eq:weak} & \path{ExtensionWeakRoots.reciprocal_root_bound}\newline \path{ExtensionWeakRoots.uniform_prime_progressions}\\
\eqref{eq:II} & \path{Part45ah.field_mobius_gap}\newline \path{Part45ah.field_liouville_gap}\\
\eqref{eq:I} & \path{Part49d.averaged_typeI}\\
\eqref{eq:prime} & \path{Part49e.mobius_fixed_prime_shift}\newline \path{Part49e.liouville_fixed_prime_shift}\\
$c_q(h)$ in Corollary~\ref{cor:signs} & \path{Part46k.squarefree_prime_density}\\
Corollary~\ref{cor:signs} & \path{ExtensionSigns.squarefree_density}\newline \path{ExtensionSigns.mobius_sign_density}\newline \path{ExtensionSigns.mobius_conditional_sign}\newline \path{ExtensionSigns.liouville_sign_density}\\
\eqref{eq:rough} & \path{ExtensionSigns.rough_prime_asymptotic}\newline \path{Part52Main.admissible_rough_cancellation}\newline \path{Part52Main.admissible_full_cancellation}\\
$q=2$ in Theorem~\ref{th:rough} & \path{Part52Main.binary_one_exact_once}\newline \path{Part52Main.binary_two_exact_once}\\
\bottomrule
\end{tabular}
\end{center}
Lemmas~\ref{lem:nine} and~\ref{lem:cubicavg} have no separate rows; they are steps in the proof of \path{Part45p.three_bin_mobius_fibre}, the declaration listed for \eqref{tb:bound}. For the squarefree density the first declaration takes fixed-modulus prime distribution as an input, and \path{ExtensionSigns.squarefree_density} proves the same density without this input. The relation $V_h(z)\asymp_{q,h}1/z$ in \eqref{eq:rough}, which follows from \eqref{eq:pi}, has no counterpart in the table. The two averaged estimates for primes used in the formal proof of the moving cutoff are \path{Part52.squarefree_prime_bv} and \path{Part52MixedPrimeBV.mixed_bv}. For the sublinear degrees needed in Section~\ref{sec:rough}, Lemma~\ref{lem:weak} gives a shorter argument in characteristic two.

\section*{AI Usage Statement}
Large language models were used to assist with the exploration of the proofs, the Lean formalization code, and the writing of the manuscript. The Lean declarations named in Section~\ref{sec:formal} have all been checked by the Lean~4 kernel and depend only on the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The author is responsible for the entire content of the paper.
\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}